\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry VII: Arf spheres and singular curves},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\VII: Arf spheres and singular curves}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
Given a numerical semigroup $S$, which cyclic unitaries have zero moments at its gaps? We determine their dimensions and give explicit formulas for arithmetic progressions. For the associated universal $C^*$-algebras we compute the ordered K-groups, distinguish $3$ types of return quotients and recover every Arf semigroup from the algebra. On Arf spheres a single matrix point separates all polynomials of bounded length. The dimensions of these polynomial spaces recover the monoid, even with infinitely many gaps. For singular curves we characterize the choices of parameters that work throughout a resolution, and give a rank test for simultaneous generation of all transforms.

\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{1.32pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Let $U$ be unitary on $\mathbb C^k$ and $v$ a cyclic unit vector, so the $U^jv$ span $\mathbb C^k$. Can we have
$$\langle U^jv,v\rangle=0\qquad(1\le j\le23,\quad j\notin\{12,14,16\})$$
at $k=20$? Yes, although it is impossible at $k=18$. The first $11$ conditions make the vectors $v,Uv,\ldots,U^{11}v$ orthonormal, giving $k\ge12$. What do the remaining conditions tell us, and which sizes actually occur?

A numerical semigroup $S\subset\mathbb N_0$ contains $0$, is closed under addition and has finitely many missing integers, called gaps. Let $E(S)$ consist of $0$ and all sizes $k$ admitting such a pair $U,v$ with $\langle U^jv,v\rangle=0$ at every gap $j$.

\begin{samepage}
\begin{theoremA} For positive integers $m,d,h,r$ with $hd<r\le m$, take
$$S=\{0\}\cup\{m+jd:0\le j\le h\}\cup[m+r,\infty)$$
in the integers. Then
$$E(S)=S\cup\{m+t:\ hd<t<r,\quad d\mid t,\quad t+hd\ge r\}$$
so every extra size is a further step of the same progression.
\end{theoremA}
\end{samepage}

In our example $m=r=12$ and $d=h=2$. Below $24$ we get
$$S\cap[1,23]=\{12,14,16\},\qquad E(S)\cap[1,23]=\{12,14,16,20,22\}$$
so the progression resumes after skipping $18$. The weights of the spectral measure at $v$ are free to vary. For general $S$ we determine $E(S)$ by a finite signed enumeration on a graph.

There are also quick tests. Write $m$ for the least positive element, $F$ for the largest gap and $g$ for the first gap above $m$, when it exists. Every $k\ge F+m+2-g$ occurs. If $m+2$ is a gap it occurs exactly when
$$\gcd\{j-m-2:j>m,\ j\notin S\}\in\{0,5,6,\ldots\}$$
where the gcd of zeros is $0$. We determine all sizes for $F\le12$.

This size problem is the first of $4$ questions on Arf spheres raised in \cite{original101}. The connection with singular curves goes back to Arf~\cite{arf}. The orders of the nonzero elements in the Arf closure of a branch form a numerical semigroup satisfying
$$a,b,c\in S,\quad a,b\ge c\quad\Longrightarrow\quad a+b-c\in S$$
called the Arf rule. Theorem A needs no such assumption.

For the second question take a numerical Arf semigroup $S$. Replace the line $\mathbb Cv$ by any closed subspace and let $P$ be its projection. The moment conditions become
$$PU^jP=0\qquad(j\notin S,\ j\ge0)$$
so if $m$ is the least positive element of $S$, the first $m$ translates of the subspace are mutually orthogonal. What changes when we bound the norm of the first possible return $PU^mP$?

Write $Q(S)$ for the universal $C^*$-algebra of a unitary $U$ and a projection $P$ satisfying these conditions. Let $\pi_r:Q(S)\to\mathcal A_r$ be the quotient imposing $\|PU^mP\|\le r$ for $0\le r\le1$.

\begin{samepage}
\begin{theoremB} Let $I_r$ be the closed ideal of $\mathcal A_r$ generated by the image of
$$h=1-\sum_{j=0}^{m-1}U^jPU^{-j}$$
under $\pi_r$. For this complementary projection we have
$$I_r=\mathcal A_r\quad(0\le r<1),\qquad I_1\subsetneq\mathcal A_1=Q(S)$$
Despite the change at the boundary, the norms satisfy
$$\lim_{r\uparrow1}\|\pi_r(x)\|=\|x\|$$
for every $x\in Q(S)$.
\end{theoremB}
\end{samepage}

For $r<1$ we describe the corner $h\mathcal A_rh$ using the first transform $\{s-m:s\in S,\ s>0\}$ and a free contraction of norm at most $r$. At $r=1$ the model also involves the $2$ defect operators of the return.

There are exactly $3$ isomorphism types of these quotients, for $r=0$, $0<r<1$ and $r=1$. Their K-groups are always $\mathbb Z^2$ and $\mathbb Z$. The order on $K_0$ detects the boundary. For $Q(S)$ the finite-dimensional models with $P$ of rank $q\ge1$ and its translates spanning the space have dimensions
$$k=s_1+\ldots+s_q,\qquad s_i\in S-\{0\}$$
and can be chosen irreducible except at $k=qm$ for $q\ge2$. The abstract algebra recovers $S$.

How does the sphere arise? For an Arf semigroup and $P$ the projection onto $\mathbb Cv$, we take
$$x_1=\frac{U}{\sqrt2},\qquad x_2=\frac{(2P-1)U}{\sqrt2}$$
as our cyclic model. The gaps tell us which letters may cross in products of coordinates and their adjoints.

Recall that a loop has a unit and bijective left and right translations. It is Moufang~\cite{Moufang} if
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. In the sphere relations a reversal of $3$ letters carries a plus sign when the corresponding elements associate and a minus sign otherwise. Here all signs are positive, as for a group. Thus $x_i x_j^* x_k=x_k x_j^* x_i$, giving half-commutation~\cite{BG} for self-adjoint coordinates.

For $N$ coordinates impose the sphere equations
$$\sum_i x_i x_i^*=\sum_i x_i^*x_i=1$$
and read $x_i$ as a step up and $x_i^*$ as a step down, starting at $0$. The height of a step is its lower endpoint. Equate words if we can match their steps preserving label, direction and height, allowing crossings only at equal heights or heights differing by a gap. If a polynomial vanishes on all matrix solutions, is it zero in the algebra?

\begin{samepage}
\begin{theoremC} Let $S\subset\mathbb N_0$ be an additive submonoid satisfying the Arf rule, possibly with infinitely many gaps. In the abstract sphere algebra $\mathcal A_S$ on $N\ge1$ coordinates let $F_l$ be the span of words of length at most $l$ in the coordinates and their adjoints. For each $l\ge1$ there is a single $*$-representation
$$\pi:\mathcal A_S\to M_d(\mathbb C),\qquad \ker\pi\cap F_l=\{0\},\qquad d\le D(N,l)$$
where the bound is independent of $S$.
\end{theoremC}
\end{samepage}

Thus one matrix model suffices for all words up to a given length. Whether finite matrices separate the elements of the completed algebra is a separate question.

How long a word do we need to see whether $d$ is a gap? For $N\ge2$ we have
$$d\notin S\quad\Longleftrightarrow\quad\left[x_1^*x_1,\sum_{|a|=d-1}x_a x_1x_1^* x_a^*\right]=0$$
where $x_a=x_{a_1}\ldots x_{a_{d-1}}$. The length $2d+2$ is optimal when the smaller distances are fixed. Even the dimensions of the spaces $F_l$ determine $S$.

For $d=1$ the word $a$ is empty and the test reads
$$1\notin S\quad\Longleftrightarrow\quad (x_1^*x_1)(x_1x_1^*)=(x_1x_1^*)(x_1^*x_1)$$
Both factors describe walks from $0$ back to $0$. One goes down first, the other up. Interchanging them crosses steps at heights $-1$ and $0$.

Finally, can one parameter $s$ work throughout a resolution? We need $s^m$ in the local ring at each stage of multiplicity $m$. Even with monomial Arf closure the first $2$ stages can disagree.

\begin{samepage}
\begin{theoremD} Let $n\ge3$ and $m\ge n(n-1)$. The branch
$$R=\mathbb C[[t^m,t^{m+n}+t^{m+n+2},t^{m+n+1}]]$$
has multiplicities $m,n,1,1,\ldots$ and monomial Arf closure
$$R^{Arf}=\mathbb C+\mathbb C t^m+t^{m+n}\mathbb C[[t]]$$
Yet if $R_1$ is the first transform, the conditions
$$s^m\in R,\qquad s^n\in R_1$$
cannot hold for a single parameter $s$ of the normalization.
\end{theoremD}
\end{samepage}

For a reduced curve the existence of common parameters can be decided by finite jet equations. With the parameters fixed, a rank test on the cotangent spaces decides whether one finite family of initial models generates every transform.

On a single branch of multiplicity $m$ it suffices to take an $m$-th root of any element of order $m$ and test its powers for membership. The first obstruction occurs at $m=4$.

The paper is organized as follows. Sections 1 and 2 recall the path relations and the cyclic models of \cite{original101}. Sections 3 and 4 determine the possible sizes. Sections 5 and 6 treat operator returns, corners, K-theory and models of higher rank. Sections 7-9 establish polynomial faithfulness by completing paths on a line to paths on order ideals. Sections 10 and 11 treat simultaneous division and generation on the resolution tree. Section 12 includes the census through $F=12$.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Semigroups and sphere relations}

A numerical semigroup $S$ is a cofinite additive submonoid of $\mathbb N_0$. Put $G=\mathbb N_0- S$, $S^+=S-\{0\}$ and $m=\min S^+$. It is Arf if $a+b-c\in S$ whenever $a,b,c\in S$ and $a,b\ge c$. The smallest such semigroup containing $S$ is its Arf closure $\widehat S$. Rosales, Garc\'ia-S\'anchez, Garc\'ia-Garc\'ia and Branco \cite{rl} compute this closure using Arf generators. Here we recognize its elements by paths.

\begin{samepage}
\begin{lem}\label{path} For $n\geq1$ join $i,j$ in $\{0,\ldots,n\}$ when $|i-j|\in S^+$. Then
$$n\in\widehat S\quad\Longleftrightarrow\quad 0\text{ and }n\text{ are connected}$$
in this finite graph.
\end{lem}
\end{samepage}

\begin{proof} The set of reachable endpoints, including $0$, contains $S$. For reachable $a,b,c$ with $a,b\ge c$ concatenate the paths
$$0\to a\to a-c\to a+b-c$$
using the path for $a$, the reverse path for $c$ and the path for $b$, with the last $2$ translated by $a-c$. We stay in $[0,a+b-c]$, proving the Arf rule.

Conversely, allow jumps in $\widehat S^+$ and take a shortest path from $0$ to $n$. Consecutive jumps in the same direction combine. If at least $3$ jumps remain, a shortest jump can be chosen in the interior, since the path stays in the interval. Its length $c$ and the neighboring lengths $a,b$ give a single jump of length $a+b-c$, a contradiction. Thus $n\in\widehat S$.
\end{proof}

The monomial relations of \cite{mon,spheres} use walks on the integer line. Read $x_i$ as a step up and $y_i$ as a step down, starting at $0$. The height of a step is the lower endpoint of the edge traversed. Thus the heights of $x_i x_j y_k y_l$ are $0,1,1,0$.

\begin{samepage}
\begin{defn} For an Arf semigroup $S$ take the sphere equations
$$\sum_{i=1}^N x_i y_i=\sum_{i=1}^N y_i x_i=1$$
We equate words whenever their steps can be matched preserving label, direction and height, with each inverted pair of matched steps having height difference in $L=\{0\}\cup G\cup(-G)$. We denote by $X_S$ the compact sphere obtained with $y_i=x_i^*$, and by $C(X_S)$ its universal $C^*$-algebra.
\end{defn}
\end{samepage}

Moving a bilateral shift through a diagonal coefficient translates it by one step. Thus if $x_i=a_iU$, with $U$ the shift $(U\xi)_h=\xi_{h+1}$ and $a_i$ diagonal, the $4$-step walk above gives
$$(x_i x_j y_k y_l\xi)_0=a_i(0)a_j(1)a_k(1)^*a_l(0)^*\xi_0$$
In general we multiply the local coefficients at the successive heights, using adjoints on reverse steps. The relations hold if at each height the coefficients form a commuting family of normal operators satisfying the sphere equations, and at heights differing by a gap every coefficient commutes with the other family and its adjoints.

\section{Cyclic models and Schur parameters}

Take a unitary $U$ on $\mathbb C^k$ and a cyclic unit vector $v$, and let $P$ be the projection onto $\mathbb Cv$. We take scalar products linear in the first variable. Our model is given by
$$x_1=U/\sqrt2,\qquad x_2=(2P-1)U/\sqrt2,\qquad x_i=0\quad(i>2)$$
for $N\geq2$ coordinates. The moment conditions are
$$PU^nP=\mu_nP,\qquad \mu_n=\langle U^n v,v\rangle=0\qquad(n\in G)$$
so the corresponding translated projections at gap distances are orthogonal. The shift calculation, or conjugation by $U$, verifies the matching relations for Arf $S$. For a general numerical semigroup we keep the moment problem itself. Write $E(S)$ for the set of these cyclic sizes together with zero. It contains $S$, by taking the uniform measure on the roots of unity of any positive order in $S$. Inclusion of semigroups preserves inclusion of these size sets. Arbitrary direct sums of characters do not answer this cyclic question.

The spectral measure of $U$ at $v$ is a probability measure on the circle with $k$ distinct atoms. Conversely multiplication by the circle coordinate with vector $1$ realizes every such measure. We use the series
$$M(z)=\langle(1-zU)^{-1}v,v\rangle,\qquad B(z)=1-\frac1{M(z)}$$
We recall the elementary part of Schur theory needed here. See Simon \cite{simon} and, for finite measures in constrained algebras, Dritschel and Undrakh \cite{du}. Algebras of bounded analytic functions supported in a numerical semigroup appear in constrained interpolation, starting with the Neil algebra $\mathbb C+z^2H^\infty$ of Davidson, Paulsen, Raghupathi and Singh \cite{dprs}. The Arf case of support preservation is explained in \cite{original101}.

\begin{samepage}
\begin{prop}\label{schur} The cyclic unitary models of size $k$, up to unitary equivalence, correspond to the finite Blaschke products $B$ of degree $k$ with $B(0)=0$. They are parametrized by
$$B_j=z\,\frac{\gamma_j+B_{j+1}}{1+\bar\gamma_j B_{j+1}},\qquad B_k=\gamma_k z,\qquad B=B_1$$
where $1\leq j<k$, $|\gamma_j|<1$ and $|\gamma_k|=1$.
\end{prop}
\end{samepage}

\begin{proof} For atoms $\lambda_l$ of masses $p_l$ we have
$$2M-1=\sum_l p_l\frac{1+\lambda_l z}{1-\lambda_l z} =\frac{1+B}{1-B}$$
The left side has positive real part in the disk and is imaginary on the circle away from its poles. Hence $B$ is rational inner of degree at most $k$, and equals $1$ at the $k$ poles. Conversely for a Blaschke product of degree $k$ the equation $B(\zeta)=1$ has $k$ simple solutions on the circle, since the argument increases strictly through $2\pi k$. Matching the poles gives the spectral measure
$$\sum_{\zeta:\, B(\zeta)=1}\frac{1}{\zeta B'(\zeta)}\,\delta_{\bar\zeta}$$
with strictly positive masses. The difference of the $2$ rational functions then has no poles on the closed disk and has zero real part on the circle. Evaluation at $0$ gives equality and total mass $1$. Finally divide $B$ by $z$ and move its value at $0$ to $0$ by a disk automorphism. This lowers the degree by one and gives the stated recursion.
\end{proof}

We number the parameters from $1$. For $1\le j\le k$ the coefficients have triangular form
$$[z^j]B=\gamma_j\prod_{l<j}(1-|\gamma_l|^2)+P_j(\gamma_1,\bar\gamma_1,\ldots,\gamma_{j-1},\bar\gamma_{j-1})$$
with $P_j$ a polynomial. The same formula holds for $[z^j]M$ with a possibly different polynomial. Indeed each earlier disk transformation contributes its derivative at $0$. Thus arbitrary sufficiently small jets of $B$ with zero constant term through degree $k-1$ can be prescribed in size $k$. The same holds for $M-1$.

Since $M=(1-B)^{-1}$, support in an additive semigroup for either series implies the same for the other by formal inversion.

\section{A graph criterion for the sizes}\label{sec:arfgraph}

We answer the size question in $2$ forms. For general $S$ the answer is a finite signed enumeration on the distance-labeled graph. It can be large. For a truncated arithmetic progression the same problem has a closed formula which we prove independently.

A finite subset of the unit circle with prescribed vanishing power sums is a spherical design for the corresponding harmonic indices. Misawa and Nishimura \cite{misnish} ask for the exact set of vanishing indices with equal weights. Cheng, Hu and Yu \cite{chy} minimize cardinality for rational designs with equal weights. In higher dimensions Hirao, Nozaki, Tasaka and Wakatsuki \cite{hntw} allow weights depending on the harmonic index. Here one choice of positive weights must work for all prescribed indices at once, and we seek every admissible cardinality.

Write $F=\max G$ when $G\ne\emptyset$. We need only test $k\in G$, since every other size is already accounted for. Use the graph of Lemma~\ref{path} on $[0,F]$, retaining the integer length of each edge and orienting it in both directions. Give the arc from $i$ to $j$, $i>j$, the weight $u_{i-j}+\mathrm i v_{i-j}$, its reverse the conjugate weight, and each loop weight $1$. All variables are real. A missing arc has weight zero. Denote the array of weights by $T$. For equally long increasing lists $I,J$ let $D(I,J)$ be the sum over bijections from $I$ to $J$ of the product of the arc weights times the sign in the displayed orders. For $I=J$ these are signed cycle covers.

Suppose $m<F$. On the vertices $0,\ldots,m-1$ only loops are available. Adding vertex $m$ gives just one more possibility besides the loops, namely the cycle $0\to m\to0$. The $2$ arcs have conjugate weights and the transposition has negative sign. Thus on $I=\{0,\ldots,m\}$ the first leading minor that can differ from $1$ is $D(I,I)=1-u_m^2-v_m^2$.

For the leading and bordered minors, put $I_j=\{0,\ldots,j-1\}$ and define
$$\Delta_j=D(I_j,I_j),\qquad L_{ab}=D(I_k\cup\{a\},I_k\cup\{b\})\quad(k\le a,b\le F)$$
Introduce $k$ further real variables $y_j$, and form the integer polynomial
$$P=\sum_{j=1}^k(y_j^2\Delta_j-1)^2+ \sum_{a,b=k}^F L_{ab}\overline{L_{ab}}$$
whose first sum tests positivity of the leading minors and whose second sum tests the rank.

\begin{samepage}
\begin{lem}\label{lem:graphzero} For a gap $k$ the moment test takes the form
$$k\in E(S)\quad\Longleftrightarrow\quad \exists\,u,v,y\text{ real with }P(u,v,y)=0$$
where $u,v$ collect the real and imaginary parts of the arc weights.
\end{lem}
\end{samepage}

\begin{proof} For an admissible measure with $k$ distinct atoms, specialize each $u_d+\mathrm i v_d$ to its $d$-th moment. The array $T$ is the Gram matrix of the monomials of degrees $0,\ldots,F$. Indeed $T_{ij}=\langle z^i,z^j\rangle$ is the moment of order $i-j$. Its first $k$ vectors are independent by the Vandermonde determinant. Thus all $\Delta_j$ in the formula are positive and all $L_{ab}$ vanish.

Conversely at a zero, the leading $k$ by $k$ block $T_0$ is positive definite by Sylvester's criterion. Writing the array in blocks gives
$$T=\begin{pmatrix}T_0&B\\ B^*&C\end{pmatrix},\qquad C-B^*T_0^{-1}B=\left(\frac{L_{ab}}{\Delta_k}\right)_{a,b=k}^F=0$$
Hence $T$ is positive semidefinite of rank $k$. Realize it by unit vectors $v_0,\ldots,v_F$. The shift on the first $F$ vectors to the last $F$ preserves all scalar products, so is well defined, and both spans are the whole $k$-space since $F\ge k$. Its unitary extension on this space has cyclic vector $v_0$ and gives the required moments through $F$, which includes every gap.
\end{proof}

We give the remaining arithmetic explicitly, to make the criterion a finite enumeration with no feasibility test left over. We use the critical-point method and the Hermite trace form as presented by Basu, Pollack and Roy \cite{bpr}. The procedure works for any integer polynomial $P\ge 0$ in $p$ variables $X=(X_1,\ldots,X_p)$. Choose an even $D>\max(\deg P,2)$ and put
$$\mathcal B=\{X^\alpha:0\le\alpha_i\le D-2\},\qquad H=D P+e\sum_i X_i^D,\qquad W=eC-H$$
where $e,C$ are formal indeterminates. Use the following branching rule on monomials. Whenever a factor $X_i^{D-1}$ occurs, choose the least such $i$ and replace that factor by
$$-e^{-1}\partial_i P$$
Expand linearly and continue until only elements of $\mathcal B$ remain. Every branch decreases total $X$-degree. Call the result $[\,\cdot\,]$. For a polynomial $A$ let
$$t(A)=\sum_{b\in\mathcal B}\operatorname{coeff}_{b}[Ab], \qquad K_j=\big(t(W^j b b')\big)_{b,b'\in\mathcal B}\quad(j=1,2)$$
Thus $t$ only counts paths ending at the monomial from which they started, with their integer multiplicities and powers of $e,C$. All these determinants may again be expanded by signed permutations.

For a nonzero Laurent polynomial in $e$ with polynomial coefficients in $C$, take the sign of the coefficient of the \emph{lowest} $e$-power and, within it, the \emph{highest} $C$-power. Use sign zero for zero. Write $V(f)$ for the number of variations in the descending list of coefficient signs of a polynomial $f(\lambda)$, omitting zeros. Set
$$\sigma(K)=V\big(\det(\lambda I-K)\big)-V\big(\det(-\lambda I-K)\big)$$
for each of the 2 symmetric matrices $K_1,K_2$.

\begin{samepage}
\begin{thm}\label{thm:signedgraph} For every numerical semigroup and every gap $k$, the distance-labeled graph above gives the criterion
$$k\in E(S)\quad\Longleftrightarrow\quad \sigma(K_1)+\sigma(K_2)>0$$
One can take $D=2k+6$ and $p=2\#(S^+\cap[1,F])+k$, so the $2$ arrays have order $(2k+5)^p$.
\end{thm}
\end{samepage}

\begin{proof} First specialize to positive real $C,e$. The critical equations for $H$ are $X_i^{D-1}+e^{-1}\partial_i P=0$. Their leading monomials in graded order are pairwise relatively prime, hence these equations form a Gr\"obner basis. Equivalently the only possible overlaps of $2$ different reduction rules are resolved by replacing both factors, since they are relatively prime. Thus $\mathcal B$ is a basis of the quotient algebra and $t$ is its multiplication trace. The forms $K_j$ are the Hermite forms with weights $W^j$.

For completeness, in a finite real algebra defined by these equations, the trace form with weight $A$ has signature equal to the sum of $\operatorname{sign} A(x)$ over the distinct real solutions. Indeed, decompose the Artinian algebra into its local factors. On each the trace kills the nilpotent radical and is a positive multiple of the residue field trace, by filtering by the powers of the maximal ideal. A real residue field contributes the indicated sign. A complex residue field with nonzero weight gives a real form of signature zero, since multiplication by $\mathrm i$ reverses the form. A zero weight contributes nothing. The ordinary signature of a symmetric matrix equals the displayed variation difference by Descartes' rule, which is exact for a real-rooted polynomial. In fact, after stripping zero roots, the $2$ variations together are at most the degree, and each bounds the corresponding root count from above. Summing the contributions of $W$ and $W^2$ gives
$$\sigma(K_1)+\sigma(K_2)=2\#\{x\in\mathbb R^p:\nabla H(x)=0,\ H(x)<eC\}$$
because a negative value of $W$ contributes opposite signs to the $2$ forms.

The stated formal signs are precisely the simultaneous signs for all sufficiently large fixed $C$ and then all sufficiently small positive $e$, because only finitely many coefficients occur. If $P(x_0)=0$, choose such a $C>\sum_i x_{0i}^D$. The coercive function $H$ has a global minimum no larger than $H(x_0)<eC$, so the count is positive. Conversely at fixed large $C$ a positive count gives points satisfying
$$\sum_i x_i^D<C,\qquad 0\le P(x)<\frac{eC}{D}$$
along $e\downarrow0$. A convergent subsequence gives a real zero. This proves the criterion by Lemma~\ref{lem:graphzero}. Finally $\deg P\le2k+4$ by construction.
\end{proof}

The same construction decides arbitrary finite forbidden positive moment sets $G$. Use every distance outside $G$ as an edge and test all $1\le k\le\max G$ by the same matrices. Larger sizes are realized by regular polygons, as are all sizes for $G=\emptyset$. No additivity entered the proof.

This integer calculation uses more than the connected components. Edges of equal length share the same variables. Even small graphs can give large arrays. For $S=\{0,3,4\}\cup[6,\infty)$ and $k=5$ we have just $6$ vertices, but $p=9$ and each array has order $15^9$.

We know from \cite{original101} that $S\subset E(S)\subset\widehat S$, and that the largest element of $\widehat S-S$, when it exists, is a size. In the example above the path $0\to4\to1\to5$ puts $5$ in $\widehat S$ by Lemma~\ref{path}. As $5$ is the largest gap, this already gives $5\in E(S)$ without forming either array. The first transform gives a further reduction.

For a finite Blaschke product of positive degree the value at $0$ has modulus strictly less than $1$. We use the disk automorphisms
$$\phi_\gamma(w)=\frac{w-\gamma}{1-\bar\gamma w},\qquad \phi_\gamma^{-1}(w)=\frac{w+\gamma}{1+\bar\gamma w}$$
with $|\gamma|<1$. They preserve Blaschke products and their degrees.

\begin{samepage}
\begin{prop}\label{seven:transform} Suppose that $T=S^+-m$ is additive. Then
$$E(S)-\{0\}=m+E(T)$$
In particular, when all the transforms are additive, iteration stops at $\mathbb N_0$ and gives $E(S)=S$.
\end{prop}
\end{samepage}

\begin{proof} Let $B$ be the Blaschke product of a cyclic model of size $k\ge1$ for $S$. Since $1,\ldots,m-1$ are gaps and $S$ is additive, the coefficients of $B$ vanish below $m$ and $B=z^mf$, with $f$ a Blaschke product of degree $t=k-m\ge0$. If $t=0$ then $k=m$, which corresponds to $0\in E(T)$. If $t\ge1$ put $\gamma=f(0)$ and $g=\phi_\gamma(f)$, a Blaschke product of degree $t$ with $g(0)=0$. We have
$$f=\gamma+(1-|\gamma|^2)\sum_{n\ge1}(-\bar\gamma)^{n-1}g^n,\qquad g=\frac{f-\gamma}{1-|\gamma|^2}\sum_{n\ge0}\left(\frac{\bar\gamma(f-\gamma)}{1-|\gamma|^2}\right)^n$$
as formal series, the second one from $1-\bar\gamma f=(1-|\gamma|^2)-\bar\gamma(f-\gamma)$. By additivity of $T$, the series $f$ is supported in $T$ if and only if $g$ is. On the other hand $B$ is supported in $S$ exactly when $f$ is supported in $T$. Since both $S$ and $T$ are additive, support of $B$ and $g$ in $S$ and $T$ is equivalent to the moment conditions, by the remark after Proposition~\ref{schur}. Conversely every Blaschke product $g$ of degree $t$ with $g(0)=0$ supported in $T$ gives $B=z^m\phi_\gamma^{-1}(g)$, of degree $m+t$, for any $|\gamma|<1$.
\end{proof}

For Arf $S$ every transform is Arf, recovering \cite{original101}. A single additive transform suffices for the proposition. For instance let $S=\{0\}\cup(6+\langle3,4\rangle)$, that is
$$S=\{0,6,9,10\}\cup[12,\infty)$$
Its transform $\langle3,4\rangle$ is additive but not Arf, since $4+4-3=5$ is missing. The only candidate for $\langle3,4\rangle$ is $5$, the largest element of its Arf closure minus itself, so it is a size. Thus $E(S)=S\cup\{11\}$.

\section{Quadratures and arithmetic progressions}

For an integer $d\ge1$ put $S/d=\{j\ge0:dj\in S\}$.

\begin{samepage}
\begin{prop}\label{prop:arfcompress} Suppose $d\mid k$ and every member of $S$ strictly between $0$ and $k$ is divisible by $d$. Then
$$k\in E(S)\quad\Longleftrightarrow\quad k/d\in E(S/d)$$
In fact every admissible Blaschke product of positive degree $k$ is of the form $B_0(z^d)$. Moreover, if $k=m+t$ with $t>0$ and $k\notin S$, then a run of $t$ consecutive gaps of $S$ anywhere in $[m,\infty)$ excludes $k$ from $E(S)$.
\end{prop}
\end{samepage}

\begin{proof} For $k>0$ the coefficients through degree $k$ of $B$ are unchanged by multiplying $z$ by any $d$-th root of unity. These coefficients determine $B$ by the triangular Schur recursion of Proposition~\ref{schur}, including its terminal phase. Thus the full rational function is invariant. Its zeros come in complete rotation orbits, with the order at zero divisible by $d$, so it descends to a Blaschke product of degree $k/d$. Support in the $2$ semigroups corresponds exactly under this substitution. The case $k=0$ is immediate.

For the last claim write $B=z^m f$ with $f=P_0/Q_0$ of degree $t$ as a Blaschke product, $\deg P_0,\deg Q_0\le t$ and $Q_0(0)=1$. The coefficients of $f$ vanish at $t$ consecutive indices beginning at some $j\ge1$. Writing $f_a=[z^a]f$ and $q_i=[z^i]Q_0$, the recurrence
$$f_a=-\sum_{i=1}^t q_i f_{a-i}\qquad(a>t)$$
from $Q_0f=P_0$ forces all coefficients from $j$ on to vanish. A polynomial inner function of degree $t$ is a phase times $z^t$, which contradicts $k\notin S$.
\end{proof}

For a shifted interval of gaps, equality in the Vandermonde bound leads to a quadrature problem. We need both the positions of the nodes and the rank of the moment map.

\begin{samepage}
\begin{thm}\label{thm:arfdesign} Let $n\ge2$, $h\ge0$ be integers, $N=n+2h$ and $I=\{h+1,\ldots,h+n-1\}$. Every probability measure $\mu$ on the unit circle satisfies
$$\int z^k\,d\mu(z)=0\quad(k\in I)\quad\Longrightarrow\quad \#\operatorname{supp}\mu\ge n$$
The solutions on exactly $n$ points $\xi_j=e^{\mathrm i\theta_j}$ in cyclic order are given by
$$\theta_{j+1}-\theta_j=\frac{2\pi}{N}(2a_j+1),\qquad \mu(\{\xi_j\})=\frac{c}{|A'(\xi_j)|},\qquad A(z)=\prod_{j=1}^n(z-\xi_j)$$
where $\theta_{n+1}=\theta_1+2\pi$, the integers $a_j\ge0$ sum to $h$ and $c$ normalizes the mass. At each such solution the map from angles and unnormalized real weights to the moments on $I$ has full real rank $2n-2$.
\end{thm}
\end{samepage}

\begin{proof} For a measure supported on at most $n-1$ points, as many consecutive vanishing moments as atoms give an invertible Vandermonde system times an invertible diagonal matrix, forcing all weights to vanish. For distinct points $\xi_j=e^{\mathrm i\theta_j}$ on the circle and positive weights $w_j$, $1\le j\le n$, put
$$\mathcal M(w,\theta)= \left(\sum_{j=1}^n w_j\xi_j^{h+l}\right)_{l=1}^{n-1}$$
With $A(z)=\prod_j(z-\xi_j)$, the equation $\mathcal M=0$ is equivalent to all $w_j\xi_j^{h+1}A'(\xi_j)$ having the same value. Indeed the kernel of the Vandermonde array with powers $0,\ldots,n-2$ is spanned by $(1/A'(\xi_j))_j$, by Lagrange interpolation. For increasing angles in an interval of length $2\pi$, the phases of these expressions, up to a common factor independent of $j$, are
$$(-1)^{n-j}\exp\big(\mathrm i(h+n/2)\theta_j\big)$$
This follows by writing each difference of $2$ unit complex numbers as $2\mathrm i$ times the sine of the half difference times the exponential of the mean angle. Thus equal phases require and suffice for odd multiples of $2\pi/N$ between successive angles. The final spacing is automatically of this form, since $N$ and $n$ have the same parity. Equality of moduli gives exactly the weights stated above. For existence take $\theta_j=2\pi(j-1)/N$.

The differential of $\mathcal M$ has real rank $2n-2$ at any such zero. Indeed let $V$ denote the Vandermonde array above and put $u_j=w_j\xi_j^{h+1}$, $v_j=1/A'(\xi_j)$. At our zero $u=\eta v$ for a nonzero scalar $\eta$. Subtracting $\eta\,d(Vv)=0$ from $d(Vu)=0$ gives $du-\eta\,dv\in\mathbb C v$. Thus every tangent vector in the kernel makes the differentials of all $u_j/v_j=w_j\xi_j^{h+1}A'(\xi_j)$ equal. In the phase formula the term independent of $j$ disappears on taking differences. The imaginary parts of the logarithmic differentials therefore give $d\theta_j=d\theta_1$ for every $j$.

This common rotation leaves all $|A'(\xi_j)|$ unchanged, so the real parts force all $dw_j/w_j$ to agree. Thus
$$\ker d\mathcal M=\operatorname{span}_{\mathbb R}\{(w,0),(0,\mathbf 1)\}$$
with the $2$ directions corresponding to scaling and rotation.

\end{proof}

The consecutive choice $\theta_j=2\pi(j-1)/N$ also has an extremal interpretation in the zero-gap theorem of Kozma and Oravecz \cite{kozmaorf}. Indeed any real trigonometric polynomial with frequencies in $I\cup(-I)$ has a zero on every closed arc of length $2\pi(n-1)/N$, since rotating the quadrature into the arc gives positive weights with weighted sum zero. On such a fixed arc the annihilating probability measure is unique, even without a restriction on the number of atoms. To see this rotate the left endpoint to zero and consider
$$\sin(N\theta/2)\prod_{l=1}^{n-2}\sin\big((\theta-2\pi l/N)/2\big)$$
Its frequencies lie in $I\cup(-I)$ by expansion. On the arc every interior zero is double and the only zeros are the $n$ displayed nodes. The integrand has constant sign away from the nodes, so any annihilating probability measure there is supported on the nodes. Theorem~\ref{thm:arfdesign} gives uniqueness and excludes all shorter arcs.

\begin{samepage}
\begin{lem}\label{lem:highquad} With $n,h,N,I$ as above, let $J$ be a finite set of positive integers. Suppose every residue of $J$ modulo $N$ lies in $I$, and at most $2$ members of $J\cup(-J)$ lie in any one residue class. Then there is a Blaschke product $f$ of degree $n$ with $f(0)\ne0$ and
$$[z^j]f=0\qquad(j\in J)$$
In particular one may take $J=I$.
\end{lem}
\end{samepage}

\begin{proof} Take one of the quadratures in Theorem~\ref{thm:arfdesign}, rotated to have $\xi_1=1$. All its nodes are $N$-th roots of unity, so all moments on $J$ vanish. Let $\mathcal M_J$ denote the map to these moments. To see that its real differential is surjective, complexify the real and imaginary rows. An invertible row operation gives the differentials for $l\in J\cup(-J)$, with a row of residue $r$ equal to
$$U_r+lV_r,\qquad U_r=\sum_j\xi_j^r\,dw_j,\qquad V_r=\mathrm i\sum_jw_j\xi_j^r\,d\theta_j$$
For $I$ the $2$ rows per residue are those with $l=r,r-N$, since $I$ is stable under negation modulo $N$. By the rank assertion of Theorem~\ref{thm:arfdesign} these rows are independent, hence all $U_r,V_r$ for $r\in I$ are independent. Choosing up to $2$ distinct values of $l$ per residue preserves independence.

For real $\delta$ near zero consider the rational function
$$f_\delta(z)=\prod_{j=1}^n \frac{1-\delta w_j-\xi_j z}{1-(1-\delta w_j)\xi_j z}$$
At $\delta=0$ it is identically $1$. The derivative of the $j$-th factor there is $-w_j(1+\xi_j z)/(1-\xi_j z)$. Hence
$$\lim_{\delta\to0}\left(\frac{[z^l]f_\delta}{-2\delta}\right)_{l\in J}=\left(\sum_{j=1}^n w_j\xi_j^l\right)_{l\in J}=\mathcal M_J(w,\theta)$$
and the vector on the left extends real analytically across zero. The real implicit function theorem now permits $w,\theta$ to vary with $\delta$ so as to keep this vector zero. For small $\delta>0$ all $1-\delta w_j$ lie strictly between zero and one. The factors are then disk automorphisms and the product has degree $n$ with nonzero constant term.
\end{proof}

\begin{samepage}
\begin{cor}\label{cor:sparseresidue} For $n\ge2$ put $J=\{g-m:g\in G,\ g>m\}$. Then
$$m+n\in E(S)\qquad\text{if}\qquad J\bmod(n+2h)\subseteq\{h+1,\ldots,h+n-1\}$$
for some $h\ge0$ with at most $2$ members of $J\cup(-J)$ in each residue class modulo $n+2h$.
\end{cor}
\end{samepage}

\begin{proof} With $f$ from Lemma~\ref{lem:highquad}, the product $B=z^m f$ is supported in $S$. Additivity gives the same for $1/(1-B)$.
\end{proof}

For instance take $S=\{0\}\cup([8,\infty)-\{11,15\})$. The choice $n=3,h=1$ gives $N=5$ and $J=\{3,7\}$, whose signed residues are $2,2,3,3$. Thus size $11$ is allowed even with the additional gap at $15$.

\begin{samepage}
\begin{thm}\label{thm:arfblock} Let $m,d,h,r$ be positive integers with $hd<r\le m$ and put
$$S=\{0\}\cup\{m+jd:0\le j\le h\}\cup[m+r,\infty)$$
with integer intervals understood. Write $L=[(r-1)/d]$. Then
$$E(S)=S\cup\{m+nd:h<n\le L,\ n+h>L\}$$
Equivalently a gap $m+t$ with $0<t<r$ occurs as a size exactly when $d\mid t$ and $t+hd\ge r$.
\end{thm}
\end{samepage}

\begin{proof} The set $S$ is additive since $2m\ge m+r$. No positive size below $m$ can occur because the first $m-1$ moments vanish. A missing candidate $m+t$ strictly between $m$ and $m+r$, if attained, has $B=z^m f$ with $f$ of degree $t$. The coefficients of $f$ below $r$ vanish outside $0,d,\ldots,hd$. In particular $f$ and $f(\omega z)$ agree through $t$ whenever $\omega^d=1$. Applying Proposition~\ref{schur} to $zf$ shows that this jet determines $f$. Thus
$$f(\omega z)=f(z)\quad(\omega^d=1),\qquad f(z)=f_0(z^d),\qquad t=nd$$
where $n$ is the degree of $f_0$. Since the size is missing, $n>h$. The run of $r-hd-1$ gaps following $m+hd$ forces $t+hd\ge r$ by Proposition~\ref{prop:arfcompress}.

Conversely $n+h>L$ means that all required vanishing coefficients of $f_0$, those at $h+1,\ldots,L$, occur in the interval of Lemma~\ref{lem:highquad}. Taking its degree $n$ product and forming $z^m f_0(z^d)$ proves the assertion.
\end{proof}

For example, with $m=r=12$ and $d=h=2$, the positive elements of $S$ below $24$ are $12,14,16$. Passing to $E(S)$ adds $20,22$. In particular $18$ is still missing from $E(S)$. When $d=h=1$ the formula recovers the consecutive case of \cite{original101}. By monotonicity, each arithmetic progression contained in the first block of a larger semigroup gives the same sufficient sizes provided that the entire indicated tail is present.

The next statement gives all the large sizes at once.

\begin{samepage}
\begin{thm}\label{seven:tail} Suppose $S$ has a gap above $m$. Let $g$ be the first such gap and $F$ the last. Then
$$k\in E(S)\qquad\text{for every}\qquad k\ge F+m+2-g$$
In particular $F\in E(S)$ whenever $m+1\in S$, and $\widehat S$ contains all integers $k\ge F+m+2-g$.
\end{thm}
\end{samepage}

\begin{proof} Put $J=\{j-m:j\in G,\ j>m\}$, so that $J\subset[g-m,F-m]$, and $h=g-m-1\ge0$. For $n\ge F-g+2$ we have $n\ge2$ and
$$J\subset I=\{h+1,\ldots,h+n-1\}=\{g-m,\ldots,g-m+n-2\}$$
With $N=n+2h$, the elements of $I$ lie in $[1,N-1]$ and have distinct residues modulo $N$. Moreover $N-I=I$, so the residues of $-J$ lie in $I$ too. Thus each residue class modulo $N$ contains at most one element of $J$ and at most one element of $-J$. Corollary~\ref{cor:sparseresidue} gives $m+n\in E(S)$, which is the first claim. If $m+1\in S$ then $g\ge m+2$, so $F\ge F+m+2-g$. The last claim follows from $E(S)\subset\widehat S$.
\end{proof}

For $S=\{0,7,8,9,10,12\}\cup[14,\infty)$ we have $g=11$ and $F=13$, so both $11$ and $13$ are sizes. At the other end of the range a gap $m+1$ is excluded by Proposition~\ref{prop:arfcompress}. At $m+2$ the recurrence has order $2$ and we can determine all its zeros.

\begin{samepage}
\begin{thm}\label{seven:second} Suppose $m+2\notin S$, and let $d\ge0$ be the greatest common divisor of the integers $j-m-2$, with $j$ ranging over the gaps $j>m$. Then
$$m+2\in E(S)\quad\Longleftrightarrow\quad d=0\ \text{ or }\ d\ge5$$
When this holds, with $q=d$ if $d\ge5$ and $q=5$ if $d=0$, a Blaschke product for the size $m+2$ is
$$B=z^m\frac{(z-\rho)(z-\rho\bar\omega)}{(1-\rho z)(1-\rho\omega z)},\qquad \omega=e^{2\pi\mathrm i/q},\qquad \rho^2=\frac{1}{4\cos^2(\pi/q)-1}$$
and the coefficients of $B/z^m$ vanish exactly at the indices $n\ge1$ with $n=2\ (q)$.
\end{thm}
\end{samepage}

\begin{proof} As in the proof of Proposition~\ref{seven:transform}, a size $m+2$ corresponds to $B=z^mf$ with $f$ a Blaschke product of degree $2$ whose coefficients $f_n$ vanish on $J=\{j-m:j\in G,\ j>m\}$. Here $2\in J$. Write $u,v$ for the conjugates of its zeros, so $|u|,|v|<1$.

If $uv=0$, a factor $z$ leaves a disk automorphism with nonzero derivative at zero, contradicting $f_2=0$. If $u=v\ne0$ then $f_n=(\alpha+\beta n)u^n$ for $n\ge1$, so $f_2=0$ is the only possible zero, and $J=\{2\}$, $d=0$.

Otherwise $f_n=\alpha u^n+\beta v^n$ for $n\ge1$, with $u\ne v$ nonzero. The condition $f_2=0$ gives $\alpha u^2=-\beta v^2$, so $\alpha\ne0$ and
$$f_n=\alpha u^n\big(1-(v/u)^{n-2}\big)\qquad(n\ge1)$$
If $J=\{2\}$ there is nothing more to prove, except existence. If $J$ contains some $j\ne2$, then $(v/u)^{j-2}=1$, so $v=u\omega$ with $\omega\ne1$ a root of unity. Let $q\ge2$ be its order. The zeros of $(f_n)_{n\ge1}$ are exactly the $n=2\ (q)$, so $J$ is admissible if and only if $q\mid d$. Note that $1\in J$ gives $d=1$, and this is excluded since $q\ge2$.

It remains to compute $f_2$. Write $f=\lambda(z-a)(z-b)/((1-uz)(1-vz))$ with $a=\bar u$, $b=\bar v$ and $|\lambda|=1$. With $h_n$ the coefficients of $1/((1-uz)(1-vz))$, namely $h_0=1$, $h_1=u+v$, $h_2=u^2+uv+v^2$, we get
$$\frac{f_2}{\lambda}=ab\,h_2-(a+b)h_1+h_0$$
Put $u=\rho e^{\mathrm i\theta}$, $v=u\omega$ and $C=|1+\omega|^2$. Then $ab\,h_2=\rho^4\bar\omega(1+\omega+\omega^2)=(C-1)\rho^4$ and $(a+b)h_1=C\rho^2$, so
$$\frac{f_2}{\lambda}=(C-1)\rho^4-C\rho^2+1=(\rho^2-1)\big((C-1)\rho^2-1\big)$$
Since $\rho<1$, we need $\rho^2=1/(C-1)$, which requires $C>2$. If $\omega=e^{2\pi\mathrm i p/q}$ then $C=4\cos^2(\pi p/q)$, and $C>2$ is possible for some $p$ prime to $q$ exactly when $q\ge5$. Thus a solution with $J\ne\{2\}$ exists if and only if $d$ has a divisor $q\ge5$, that is $d\ge5$. For $J=\{2\}$ the same formulas with any $q\ge5$ give a solution, and this is the displayed one, with $\theta=0$ and $p=1$.
\end{proof}

For instance $S=\{0,m,m+1\}\cup[m+3,\infty)$ with $m\ge3$ has $d=0$, and $m+2$ is a size, as in Theorem~\ref{thm:arfblock}. For $m\ge8$, deleting $m+7$ gives $d=5$. Deleting $m+6$ instead gives $d=4$ and excludes $m+2$. The pattern $J=\{2,7\}$ is not covered by Corollary~\ref{cor:sparseresidue}, whose quadrature nodes are roots of unity. Here the poles $\rho^{-1},(\rho\omega)^{-1}$ are on a circle of radius $\sqrt{4\cos^2(\pi/q)-1}$, tending to $\sqrt3$ as $q\to\infty$.

In Theorem~\ref{thm:arfdesign} the minimal quadratures are described by the integers $a_j$. Let us count them.

\begin{samepage}
\begin{prop}\label{seven:necklace} Up to rotation of the circle, the quadratures on exactly $n$ points in Theorem~\ref{thm:arfdesign} correspond to the necklaces with $n$ black and $h$ white beads. Their number is
$$\frac{1}{n+h}\sum_{e\mid n,\ e\mid h}\varphi(e)\binom{(n+h)/e}{n/e}$$
with $\varphi$ the Euler function. Those having $1$ as a node are counted by $\binom{n+h-1}{n-1}$.
\end{prop}
\end{samepage}

\begin{proof} A quadrature is given by its first angle and the cyclic sequence $(a_1,\ldots,a_n)$, the weights being determined. A rotation maps nodes to nodes and shifts the labels cyclically. Thus the classes are the sequences $(a_j)$ of integers $a_j\ge0$ with sum $h$ up to cyclic shift. Write a black bead followed by $a_j$ white beads, for $j=1,\ldots,n$. This gives the stated bijection, and Burnside's lemma gives the count. When $1$ is a node we label it $\xi_1$, and then the sequence is arbitrary, with $\binom{n+h-1}{n-1}$ choices.
\end{proof}

For $n=3$, $h=2$ we get $2$ necklaces, corresponding to the sequences $(2,0,0)$ and $(1,1,0)$, and $6$ quadratures with a node at $1$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x in {0,7}{
 \draw[gray] (\x,0) circle (.78);
 \draw[gray] (\x+2.55,0) circle (.93);
 \foreach \j in {0,1,2,3,4} \draw[black,fill=white] (\x,0) ++({90+72*\j}:.78) circle (3.3pt);
 \foreach \j in {0,1,2,3,4,5,6} \fill[gray!65] (\x+2.55,0) ++({90+360*\j/7}:.93) circle (1.45pt);
 \node at (\x+1.25,0) {$\to$};
}
\foreach \j in {0,3,4} \fill (0,0) ++({90+72*\j}:.78) circle (3.3pt);
\foreach \j in {0,2,4} \fill (7,0) ++({90+72*\j}:.78) circle (3.3pt);
\foreach \j in {0,5,6} \fill[citeblue] (2.55,0) ++({90+360*\j/7}:.93) circle (3.25pt);
\foreach \j in {0,3,6} \fill[citeblue] (9.55,0) ++({90+360*\j/7}:.93) circle (3.25pt);
\node at (0,0) {$(2,0,0)$};
\node at (7,0) {$(1,1,0)$};
\node[citeblue] at (2.55,0) {$(5,1,1)$};
\node[citeblue] at (9.55,0) {$(3,3,1)$};
\end{tikzpicture}

{\small The $2$ necklaces and the successive spacings in units of $2\pi/7$.}
\end{center}

The program \texttt{necklaces.py} checks the count, moments and rank for $n\le6$, $h\le4$. The program \texttt{second.py} tests the degree $2$ products and uses \texttt{sizes.py} to search for solutions in the excluded cases.

\section{The return block and K-theory}

Fix a numerical semigroup $S$ with least positive element $m$ and gaps $G$. In a cyclic model the projection onto the distinguished vector has rank $1$. We now allow its range to be any closed subspace.

\begin{samepage}
\begin{defn} Write $Q(S)$ for the universal $C^*$-algebra generated by a unitary $U$ and a projection $P$ subject to
$$PU^nP=0\qquad(n\in G)$$
For $|a|<1$ let $Q(S,a)$ be the quotient obtained by imposing $PU^mP=aP$.
\end{defn}
\end{samepage}

Let $E=PH$ in a representation on $H$. The spaces $U^j E$ for $0\le j<m$ are mutually orthogonal because $1,\ldots,m-1$ are gaps. Write
$$H=\left(\bigoplus_{j=0}^{m-1}U^j E\right)\oplus K_0,\qquad U|_{U^{m-1}E\oplus K_0}=\begin{pmatrix}A&b\\c&D\end{pmatrix}$$
identifying the first copy of $E$ with the last via $U^{m-1}$. The first $m-1$ copies shift forward and the indicated unitary block returns the last copy and $K_0$ to the first and $K_0$. Expansion by the first return gives
$$1-M(z)^{-1}=z^m(A+zb(1-zD)^{-1}c),\qquad M(z)=\sum_{j\ge0}PU^jP|_E z^j$$
Indeed a first visit either returns directly at time $m$ or traverses $K_0$ before returning. Cutting at that visit gives the renewal equation for $M$. A full projection generates the whole algebra as a closed ideal. The scalar case of the ensuing construction is treated in \cite{original101}.

We resolve the first-return question using $2$ defect operators. An invertible defect in a unital $C^*$-algebra entails a uniform norm bound. For the universal problem one must keep track of that bound. At the boundary we give the gluing by explicit generators, and identify the obstruction to dropping it. For the operator Schur transformation see Constantinescu \cite{con} and Arlinski\u\i\ \cite{arlop}. The defect operators occur together in the Julia operator, as in Robinson \cite{robop}. Our concern is the passage through the semigroup relations and the resulting universal algebras.

Put $T=S^+-m$. For the free-parameter description we assume only that $T$ is additive. This includes every Arf $S$, for which $T$ is the first transform. For $0\le r\le1$ let $\mathcal A_r$ be the quotient of $Q(S)$ given by $\|PU^mP\|\le r$. Thus $\mathcal A_1=Q(S)$. Let $\mathcal B_r$ be generated universally by the unitary $W$ and projection $Q$ of $Q(T)$ together with
$$a=QaQ,\qquad \|a\|\le r$$
There is no requirement that $a$ commute with the compressed powers of $W$. Setting $a=0$ gives a retraction onto $Q(T)$. In the corner with unit $Q$ write
$$d=(Q-a^*a)^{1/2},\qquad e=(Q-aa^*)^{1/2}$$
In the corner with unit $\operatorname{diag}(Q,1)$ of $M_2(\mathcal B_r)$ we have the unitary $V$ and the projection $f$ given by
$$
V=\begin{pmatrix}a&eW\\ d&(1-Q-a^*)W\end{pmatrix},
 \qquad f=\begin{pmatrix}Q&0\\0&0\end{pmatrix}
$$
Indeed $ad=ea$ by polynomial approximation, so the Julia matrix on $2$ copies of $Q$ is unitary. Extend it by $1-Q$ on the second summand and multiply on the right by $\operatorname{diag}(Q,W)$. Denote by $\mathcal D_r=C^*(f,V)$ the unital subalgebra in this corner. Equivalently we keep the entries in their matrix positions, so the maps between the $2$ summands use $d$ and $eW$. This is the precise meaning of gluing along the defects.

We can compute the K-groups directly. For a set $G$ of positive integers write $Q_G$ for the universal $C^*$-algebra of a unitary $U$ and a projection $P$ with $PU^nP=0$ for $n\in G$, so that $Q(S)=Q_G$ for the gaps $G$ of $S$.

\begin{samepage}
\begin{thm}\label{seven:K} For every set $G$ of positive integers we have
$$K_0(Q_G)=\mathbb Z[1]\oplus\mathbb Z[P],\qquad K_1(Q_G)=\mathbb Z[U]$$
In particular $K_*(Q(S))$ is the same for all numerical semigroups $S$.
\end{thm}
\end{samepage}

\begin{proof} Put $P_n=U^nPU^{-n}$ for $n\in\mathbb Z$. Then $P_iP_j=U^iPU^{j-i}PU^{-j}$, so the relations are $P_iP_j=0$ for $|i-j|\in G$, using adjoints for $i>j$. Let $\mathcal A^0$ be generated, without adjoining a unit, by universal projections $P_n$, $n\in\mathbb Z$, with these relations, and $\mathcal A$ its unitization. The shift $\sigma(P_n)=P_{n+1}$ is an automorphism, and by the universal properties
$$Q_G=\mathcal A\rtimes_\sigma\mathbb Z$$
with $U$ implementing $\sigma$ and $P=P_0$.

Let $q:\mathcal A^0\to c_0(\mathbb Z)$ send $P_n$ to the indicator $\delta_n$, which is possible since the $\delta_n$ are mutually orthogonal. Let $K$ be the compact operators on $\ell^2(\mathbb Z)$, with matrix units $e_{ab}$, and for each $n$ choose a continuous path $R_n(t)$ of rank one projections from $e_{nn}$ at $t=0$ to $e_{00}$ at $t=1$. For $n\ne0$ we can rotate the $n$-th basis vector to the zeroth in the plane they span, keeping $R_0$ fixed. The paths need not preserve orthogonality.

The elements $P_n\otimes R_n$ are projections in $C([0,1],\mathcal A^0\otimes K)$, and $P_iP_j=0$ implies $(P_i\otimes R_i)(P_j\otimes R_j)=0$. So there is a $*$-morphism $\Phi$ with $\Phi(P_n)=P_n\otimes R_n$. At $t=1$ we get the corner embedding $x\to x\otimes e_{00}$, inducing the identity on K-theory. At $t=0$ the projections $P_n\otimes e_{nn}$ are mutually orthogonal, so the map factors through $q$.

Indeed it is $\iota\circ q$ with $\iota(\delta_n)=P_n\otimes e_{nn}$. Thus $\iota_*q_*=1$. Also $(q\otimes1)\circ\iota$ sends $\delta_n$ to $\delta_n\otimes e_{nn}$, and this is the identity on $K_*(c_0(\mathbb Z))$. Hence $q_*$ is an isomorphism, and
$$K_0(\mathcal A)=\mathbb Z[1]\oplus\bigoplus_{n\in\mathbb Z}\mathbb Z[P_n],\qquad K_1(\mathcal A)=0$$
with $\sigma_*$ fixing $[1]$ and shifting the $[P_n]$, since $q$ is equivariant.

The Pimsner-Voiculescu sequence \cite{pv} reduces, since $K_1(\mathcal A)=0$, to
$$K_0(\mathcal A\rtimes\mathbb Z)={\rm coker}(1-\sigma_*),\qquad K_1(\mathcal A\rtimes\mathbb Z)=\ker(1-\sigma_*)$$
for $1-\sigma_*$ acting on $K_0(\mathcal A)$. The kernel consists of the multiples of $[1]$, since a finitely supported shift invariant family vanishes, and it corresponds to the class of the implementing unitary. The cokernel is $\mathbb Z^2$, via $(a,(b_n))\to(a,\sum_nb_n)$, with basis the images of $[1]$ and $[P_0]$.
\end{proof}

For $G=\emptyset$ we recover the groups of the unital free product of $C(\mathbb T)$ and $\mathbb C^2$, in agreement with Cuntz \cite{cu}. For $Q(S)$ we can also compute the order. The first $m$ translates are orthogonal. Thus
$$h=1-\sum_{j=0}^{m-1}U^jPU^{-j},\qquad [1]=m[P]+[h]$$
gives a second projection. We claim that
$$K_0(Q(S))^+=\mathbb N_0[P]+\mathbb N_0[h],\qquad \{\tau(P):\tau\text{ a tracial state}\}=[0,1/m]$$
with no further restrictions. Indeed the $m$-cycle with $P$ of rank one and a character with $P=0$ send $x[P]+y[h]$ to $x$ and $y$ under ordinary ranks. Thus $x,y\ge0$, and this suffices. The same models with normalized traces give both endpoints, and positivity of $h$ gives the bound.

For finite $G$, finite matrices already give the full norm on $Q_G$. In any representation tensor $U$ by the bilateral shift on $\ell^2(\mathbb Z)$ and $P$ by the identity. Normalized indicators of long intervals are almost invariant under every fixed shift, so the norm of a polynomial cannot decrease. Conjugate on fiber $j$ by $U^{-j}$. We now have the shift alone and diagonal projections $U^{-j}PU^j$. On a finitely supported test vector only finitely many intermediate vectors occur in evaluating the polynomial. Work on their common finite-dimensional span in the original Hilbert space, replacing each diagonal projection by the projection onto the span of its outputs in this calculation. This preserves the computation and all required orthogonalities. Close the interval of fibers into a cycle, padding by more zeros than the largest forbidden distance, or one zero for $G=\emptyset$. The resulting matrices give the same value on the test vector. Approximation proves the assertion.

\section{Return quotients and matrix sizes}

\begin{samepage}
\begin{thm}\label{op:glue} Put $q=\operatorname{diag}(f,\ldots,f,1_{\mathcal D_r})$, with $m-1$ copies of $f$, and $p=\operatorname{diag}(Q,\ldots,Q,1)$, with $m$ copies of $Q$. There are canonical identifications
$$\mathcal A_r\simeq qM_m(\mathcal D_r)q \ \subset\ pM_{m+1}(\mathcal B_r)p$$
The first expression is a full corner for every $r$. For $r<1$ we have
$$qM_m(\mathcal D_r)q=pM_{m+1}(\mathcal B_r)p,\qquad h\mathcal A_rh\simeq\mathcal B_r$$
where $h=1-\sum_{j=0}^{m-1}U^jPU^{-j}$ is full. At $r=1$ the inclusion is proper, even up to abstract isomorphism of the $2$ corners, and $h$ is not full. Nevertheless the quotient maps $\pi_r:Q(S)\to\mathcal A_r$ satisfy
$$\|x\|=\lim_{r\uparrow1}\|\pi_r(x)\|$$
for every $x\in Q(S)$.
\end{thm}
\end{samepage}

\begin{proof} \emph{The map into the matrix algebra.} Use the forward shift on the first $m-1$ successive $Q$ blocks. From the last $Q$ block and the final $1$ block to the first $Q$ block and the final $1$ block use $V$. This gives $U$, and $P$ is the first $Q$ block. To check the gaps it is helpful to work on a Hilbert space $K$ for $\mathcal B_r$, with $E=QK$, inclusion $J:E\to K$, and $a$ represented on $E$ by $A$. Use $d,e$ also for the defects on $E$. The return block has entries
$$
\begin{pmatrix} A&b\\c&D\end{pmatrix},\qquad
b=eJ^*W,\quad c=Jd,\quad D=(1-J(1+A^*)J^*)W
$$
In formal series on $E$ set
$$H(z)=\sum_{n\ge1}J^*W^nJz^n,\qquad Y(z)=zJ^*W(1-zD)^{-1}J$$
The resolvent identity gives $Y=H-H(1+A^*)Y$. Thus $H$ is supported in $T$ exactly when $Y$ is, by recursion on positive degree and additivity of $T$. As in Section 5, for $M(z)=\sum_{n\ge0}PU^nP|_E z^n$ one has
$$1-M^{-1}=z^m\big(A+z b(1-zD)^{-1}c\big) =z^m(A+eYd)$$
Additivity of $S$ makes the gap conditions on $M$ equivalent to support of $1-M^{-1}$ in $S$. Hence the prescribed $W,Q$ give a representation of $\mathcal A_r$, including when the defects have kernels.

\emph{Faithfulness including singular defects.} Conversely take an arbitrary representation of $\mathcal A_r$ on $E^{\oplus m}\oplus K_0$ as in Section 5, now with the unitary return block $\left(\begin{smallmatrix}A&b\\ c&D_0\end{smallmatrix}\right)$. Set $d=(1-A^*A)^{1/2}$, $e=(1-AA^*)^{1/2}$, $X=\ker d$, $Z=\ker e$. Then $A:X\to Z$ is unitary with inverse $A^*|_Z$. Polar decomposition gives isometries
$$J_0:X^\perp\to K_0,\quad L_0:Z^\perp\to K_0,\qquad c=J_0d,\quad b^*=L_0e$$
Block unitarity implies $D_0L_0=-J_0A^*$ on $Z^\perp$. Indeed $D_0b^*=-cA^*$ and $dA^*=A^*e$, and $eE$ is dense in $Z^\perp$. Likewise $D_0^*J_0=-L_0A$ on $X^\perp$. The diagonal block identities now show that $D_0$ maps the orthogonal complement of $L_0Z^\perp$ unitarily onto the orthogonal complement of $J_0X^\perp$ in $K_0$.

Enlarge $K_0$ to $K=K_0\oplus\bigoplus_{j\in\mathbb Z}X_j$, with $X_j$ copies of $X$. Extend $J_0,L_0$ to isometries $J,L:E\to K$ by sending $x\in X$ to $x$ in $X_0$ under $J$, and $y\in Z$ to $A^*y$ in $X_{-1}$ under $L$. Define the unitary $W$ by
$$WL=J,\qquad W|_{K_0\ominus L_0Z^\perp}=D_0|_{K_0\ominus L_0Z^\perp}, \qquad W:X_j\to X_{j+1}\quad(j\ne-1)$$
using the identity between the indicated copies. These domains and ranges are orthogonal decompositions. Put $Q=JJ^*$ and $a=JAJ^*$. Then $D=(1-J(1+A^*)J^*)W$ equals $D_0$ on $K_0$ and is the shift on the extra copies with a minus sign on the step from $-1$ to $0$. Also $Jd$ has image in $K_0$ and $eJ^*W$ vanishes on the extra summand and agrees with $b$ on $K_0$. Thus the original representation is a reducing summand of the constructed one, provided $Q,W$ satisfy the required gap equations.

To see this, write $Y_n=J^*WD^{n-1}J$ for $n\ge1$. We have
$$Y_nX=0,\qquad Y_nE\subset Z^\perp$$
since the shift from $X_0$ moves strictly forward and $J^*WK_0\subset Z^\perp$. The original gap conditions imply $eY_nd=0$ for $n\notin T$ by the first-return formula. Injectivity of $e$ on $Z^\perp$ and density of $dE$ in $X^\perp$ therefore imply $Y_n=0$ at those gaps. The resolvent identity gives $QW^nQ=0$ at the same gaps. This proves faithfulness without dividing by an operator of nonclosed range.

\emph{Identification of the image.} Inside the large corner the operators $U^iP(U^*)^j$, $0\le i,j<m$, are the matrix units on the $m$ equal blocks. Together with $h$ they give the cyclic permutation $R$ on these blocks, acting by the identity on the last summand. Then $R^*U$ is the identity on the first $m-1$ blocks and $V$ on the remaining pair. Compressing to that pair gives $V$ and $f$. The matrix units connect its $f$ subprojection to every earlier block. Multiplying on either side by them gives all the entries of $qM_m(\mathcal D_r)q$. Conversely the generators belong to this corner. Its last unit shows fullness, and this argument includes $m=1$.

If $r<1$, the top left block gives $a$, hence also $d^{-1},e^{-1}$ in that block. Multiplying the bottom left entry by $d^{-1}$ gives the inclusion of the $Q$ block into the last block. We recover $Q$ and $a$ there, and the upper right entry gives $QW$ there by $e^{-1}$ and the inclusion. Adding $(Q+a^*)W$ to the bottom right entry gives $W$. Consequently the whole large corner is obtained and $h$ is full.

\emph{Boundary and norms.} At $r=1$, take the cyclic shift on $\mathbb C^m$ with arbitrary unit phase on the last step and let $P$ be the first coordinate projection. Every positive multiple of $m$ is in $S$, so this irreducible representation satisfies the relations and kills $h$. In the large corner, a representation nonzero on the last copy of $Q$ has dimension at least $m+1$, by equivalence of the $m+1$ orthogonal copies. If it kills that copy, it factors through the algebra of one unitary, since all the other copies and $a$ vanish. This rules out an isomorphism for $m>1$. For $m=1$ the character space of $Q(S)$ is $2$ disjoint circles, according as $P=0$ or $1$, while the large corner has just the circle with $Q=0$.

\emph{Norm approximation.} In any representation of $Q(S)$ put
$$U_t=U\otimes\operatorname{diag}(1,e^{it}),\qquad P_t=P\otimes vv^*,\qquad v=2^{-1/2}(1,1)^{\top}$$
The compressed powers are
$$P_tU_t^nP_t=PU^nP\otimes\frac{1+e^{int}}2vv^*,\qquad \|P_tU_t^mP_t\|\le|\cos(mt/2)|$$
so all gaps remain zero and the first return is strictly contractive for $0<t<2\pi/m$. At $t=0$ the original representation is a reducing summand. By norm continuity on polynomials, then by contractivity on the completion, the supremum over the strict quotients gives the full norm. The quotient norms are nondecreasing in $r$, proving the limit. Moreover it suffices to take finite matrices with strictly contractive first return. This follows by applying the construction to the finite-dimensional representations separating $Q(S)$.
\end{proof}

\begin{samepage}
\begin{cor}\label{op:strict} Put $A=PU^mP$. If $P-A^*A$ is invertible in the $P$ corner of a quotient $\rho:Q(S)\to B$, then
$$\rho=\widetilde\rho\circ\pi_r,\qquad \widetilde\rho:\mathcal A_r\to B,\qquad 0\le r<1$$
for some $r$. There is no single universal quotient with invertible defect covering all such representations.
\end{cor}
\end{samepage}

\begin{proof} Invertibility is equivalent to $A^*A\le r^2P$ for some $r<1$ when $P\ne0$, and the zero projection satisfies every bound. Applying the tensor perturbation to the cyclic shift representation in the proof of Theorem~\ref{op:glue} attains every return norm below one. A universal quotient covering all strict bounds would have return of norm one.
\end{proof}

\begin{samepage}
\begin{rem} For any numerical $S$, even when $T$ fails to be additive, the same construction gives a constrained version. In $\mathcal B_r$ replace all the $QW^nQ$ gap conditions by
$$QW\big((1-Q-a^*)W\big)^{n-1}Q=0\qquad(n\ge1,\ n\notin T)$$
These are precisely the $Y_n$ conditions. The proof through the identification of the image, including equality for $r<1$, uses only additivity of $S$ once the $Y_n$ conditions are used directly. The $2$-dimensional tensor perturbation preserves any prescribed set of zero compressed powers, so the norm formula also holds here.
\end{rem}
\end{samepage}

We return to the additive transform case to compare K-groups.

\begin{samepage}
\begin{prop}\label{seven:Kr} Assume $T$ is additive. For $0\le r\le1$ the quotient map $\pi_r:Q(S)\to\mathcal A_r$ is an isomorphism on K-theory. The group $K_0(\mathcal A_r)$ has basis $[P],[h]$, and $[1]=m[P]+[h]$.
\end{prop}
\end{samepage}

\begin{proof} By Theorem~\ref{seven:K}, at $r=1$ the basis change is $[h]=[1]-m[P]$. Let $r<1$. For $0\le s\le1$ the map $a\to sa$, fixing $W,Q$, defines an endomorphism $\alpha_s$ of $\mathcal B_r$, continuous in $s$. Since $\alpha_1=1$ and $\alpha_0$ is the composition of the retraction onto $Q(T)$ with the inclusion, the inclusion $Q(T)\subset\mathcal B_r$ is a homotopy equivalence. By Theorem~\ref{op:glue} the algebra $\mathcal A_r$ is a full corner of $M_{m+1}(\mathcal B_r)$, with $P$ corresponding to the first $Q$ block and $h$ to the last unit block. So $K_0(\mathcal A_r)$ has basis $[P],[h]$, corresponding to $[Q],[1]$, and $1=h+\sum_jU^jPU^{-j}$ gives $[1]=m[P]+[h]$. Since $[1],[P]$ is then also a basis, $\pi_r$ is an isomorphism on $K_0$, by Theorem~\ref{seven:K}.

For $K_1$, write $U=RV'$ as in the proof of Theorem~\ref{op:glue}, with $R$ the cyclic permutation of the $m$ equal blocks and $V'$ equal to $V$ on the last $2$ blocks. The class of $R$ is trivial, since the unitary group of $M_m(\mathbb C)$ is connected. Deforming $a$ to $0$ inside $\mathcal B_r$ deforms $V$ to
$$V_0=\begin{pmatrix}0&Q\\ Q&1-Q\end{pmatrix}\begin{pmatrix}Q&0\\0&W\end{pmatrix}$$
and the first factor is a swap of $2$ equivalent copies of $Q$, again with trivial class. Hence $[U]$ corresponds to $[W]$, a generator.
\end{proof}

The underlying groups therefore miss the change at the boundary. The order detects it. Put $b_0=\min T^+$, still assuming $T$ additive. For $r<1$, in the last block of Theorem~\ref{op:glue} we have $b_0$ orthogonal translates of $Q$. Each is equivalent to $P$. Thus
$$K_0(\mathcal A_r)^+=\mathbb N_0[P]+\mathbb N_0([h]-b_0[P]),\qquad [1]=(m+b_0)[P]+([h]-b_0[P])$$
where necessity follows as before by using $P=0$ and the cyclic shift of size $m+b_0$ with $P$ of rank one. The latter has zero first return at time $m$. In particular $\pi_r$ fails to be an order isomorphism for every $r<1$.

We now fix the rank $q$ of $P$. Let $E_q(S)$ be the set of dimensions $k$ of models $(U,P)$ in which the translates of $E=P\mathbb C^k$ span $\mathbb C^k$. For instance the $m$-cycle realizes $m\in E_1(S)$, whereas adjoining a character with $P=0$ destroys spanning. Thus $E_0(S)=\{0\}$ and $E_1(S)=E(S)-\{0\}$. Write $qL$ for the sum of $q$ copies of a set $L$. The product of $2$ scalar Blaschke products supported in $S$ is again supported in $S$, so $E(S)$ is additive.

What part of the dimension is forced by the rank? The first $m$ translates of $E$ are mutually orthogonal, so
$$k=qm+t,\qquad t=\dim\left(E\oplus UE\oplus\ldots\oplus U^{m-1}E\right)^\perp$$
For instance, take $S=\{0,3\}\cup[5,\infty)$ and $q=2$. A pair of $3$-cycles gives $t=0$. Replacing one of them by a $5$-cycle gives $t=2$. A $4$-cycle would violate the gap condition at $4$. Can we still obtain $t=1$ by allowing the cycles to mix?

\begin{samepage}
\begin{thm}\label{seven:rank} For every numerical semigroup $S$ and $q\ge1$ we have
$$qE_1(S)\subset E_q(S)\subset E_1(S)\cap q\widehat S^+$$
for models with spanning translates. If $T=S^+-m$ is additive, then
$$E_q(S)=qm+E(T)=qE_1(S)$$
and each such dimension admits an irreducible model of rank $q$ except $qm$ when $q\ge2$. In particular for Arf $S$ the dimensions are exactly $s_1+\ldots+s_q$ with $s_i\in S^+$, with only the same exception for irreducibility.
\end{thm}
\end{samepage}

\begin{proof} Direct sums prove the first inclusion. In any spanning model write $t=k-qm$ and use the return block and its transfer function
$$V=\begin{pmatrix}A&b\\ c&D\end{pmatrix},\qquad f(z)=A+zb(1-zD)^{-1}c,\qquad 1-M^{-1}=z^mf$$
from Section 5, so $D$ acts on the remaining $t$ dimensions. No eigenvalue of $D$ has modulus one. Otherwise unitarity would give an eigenline of $U$ orthogonal to $E$. The determinant identity
$$\det f(z)=\frac{\det\begin{pmatrix}A&zb\\c&zD-1\end{pmatrix}}{\det(zD-1)}
=\det V\,\frac{\det(D^*-z)}{\det(1-zD)}$$
follows by the Schur complement and multiplication on the left by $V^*$. Thus $\det f$ is a scalar Blaschke product of degree $t$, including a phase at $t=0$.

By formal inversion $z^mf$ is supported in $S$. Its determinant is supported in $S$ by additivity, has degree $k$ and vanishes at zero. This proves $k\in E_1(S)$. If $T$ is additive then $\det f$ is supported in $T$, so $t\in E(T)$ by moving the constant term to zero when $t>0$. Conversely $qm+E(T)=qE_1(S)$ by Proposition~\ref{seven:transform} and additivity of $E(T)$. For Arf $S$ this gives $qS^+$ since $E(S)=S$. Applying the Arf case to $\widehat S$ gives the remaining inclusion for general $S$.

\emph{Mixing the summands.} At $k=qm$ the block $A$ is unitary. Diagonalizing it splits the model into $q$ cycles, giving precisely the stated exception. For $t>0$ in $E(T)$ start with a scalar model of size $m+t$ having first return $\gamma$ with $0<\gamma<1$. This is possible by Proposition~\ref{seven:transform}. Add $q-1$ cycles of size $m$, so $A={\rm diag}(\gamma,1,\ldots,1)$. Choose the cyclic permutation $O$ on this basis of $E$ and replace $U$ by
$$U'=(OP+1-P)U,\qquad 1-M'^{-1}=O(1-M^{-1})$$
where the second equality follows by multiplying the first row of the return block by $O$. Formal inversion preserves the gap conditions. Any $U'$-invariant subspace orthogonal to $E$ is also $U$-invariant, since on it $U'=U$. Thus spanning is preserved.

The compressed algebra contains $OA$, hence its modulus $A$, the spectral projection onto the first basis vector and $O$. These generate $M_q(\mathbb C)$. An operator commuting with $P,U'$ is therefore scalar on $E$, and hence everywhere by spanning.
\end{proof}

In our example $T=\{0\}\cup[2,\infty)$ is Arf, so $E_2(S)=\{6\}\cup[8,\infty)$. The search in \texttt{necessity.py} illustrates the missing dimension $7$. For $S=\{0,6,9,10\}\cup[12,\infty)$ we have $T=\langle3,4\rangle$ and $E_2(S)=\{12\}\cup[15,\infty)$. The program \texttt{ranks.py} checks gaps, spanning and commutants for $7$ Arf semigroups, $q\le3$ and $k\le13$.

There is also a precise descent of the rank. Suppose again that $T$ is additive. In a spanning model put $j={\rm rank}(1-A^*A)$. Then
$$E_q(S)=\bigcup_{j=0}^q\big(qm+E_j(T)\big)$$
with the term indexed by $j$ giving exactly the dimensions at that defect rank. Indeed twist as above by a unitary $O$ with $OA=|A|$. The $1$-eigenspace gives $q-j$ cycles and the remaining first return is strict. The construction of Theorem~\ref{op:glue} now gives a model $(W,Q)$ on the remaining $t$ dimensions with $\operatorname{rank} Q=j$, without extra copies. A reducing subspace for $W$ orthogonal to $Q$ would give one for $U'$ orthogonal to $E$. Conversely use any spanning $(W,Q)$ and a strict $a$ on $Q$, adding the $q-j$ cycles. A reducing subspace orthogonal to $E$ lies in the last block, where the bottom left entry and the top right entry of $V$ in Section 5 force $Q$ and $QW$ to vanish on it. There $U$ acts by $W$. This proves spanning in both directions.

We can now distinguish all the possible quotients, even without specifying their generators.

\begin{samepage}
\begin{cor}\label{seven:three} If $T$ is additive, there are exactly $3$ isomorphism types of $\mathcal A_r$, corresponding to
$$r=0,\qquad 0<r<1,\qquad r=1$$
as unital $C^*$-algebras.
\end{cor}
\end{samepage}

\begin{proof} For $0<r<1$ rescale the free contraction in $\mathcal B_r$ and use the full corner description. The positive cone has $2$ indecomposable generators, with coefficients $m+b_0,1$ in the unit for $r<1$ and $m,1$ at $r=1$. This separates the last case and identifies $[P]$ intrinsically in the strict cases, since $m+b_0>1$.

At $r=0$ we have $\mathcal A_0=Q(S-\{m\})$, with least positive element $m+b_0$. Thus every model of rank $2$ in dimension $2(m+b_0)$ splits into cycles. For $0<r<1$ take the scalar models
$$z^m\frac{\gamma+z^{b_0}}{1+\gamma z^{b_0}},\qquad z^{m+b_0}\qquad(0<\gamma<r)$$
and twist their sum by the transposition. The return is now $\gamma$ times a matrix unit off the diagonal, so the model is irreducible by the preceding argument. Rank is read by applying the induced map on $K_0$ to $[P]$.
\end{proof}

The unrestricted algebra contains further information about the gaps.

\begin{samepage}
\begin{cor}\label{seven:recover} As an abstract $C^*$-algebra, $Q(S)$ determines $E(S)$, $\widehat S$ and the number of gaps of $S$. Consequently for numerical semigroups $S,S'$ we have
$$Q(S)\simeq Q(S')\quad\Longrightarrow\quad S=S'$$
if either semigroup is Arf.
\end{cor}
\end{samepage}

\begin{proof} The dimensions of the irreducible finite-dimensional representations are $\{1\}\cup E_1(S)$. Indeed for $P\ne0$ irreducibility implies spanning, and every spanning rank one model is irreducible. The case $P=0$ gives characters. The ordered group with unit identifies $m$ and settles $m=1$. Otherwise it identifies $[P]$ as above. We obtain $E(S)$ and then $\widehat S$ by $S\subset E(S)\subset\widehat S$.

For $k>F=\max G$ consider irreducible representations of dimension $k$ with ${\rm rank}\,P=1$, modulo unitary equivalence. With the pointwise norm topology before taking the quotient, the resulting space is a real manifold of dimension
$$2k-1-2\#G$$
by the following argument. The spectral description in Section 2 identifies it with $k$ distinct circle points and their positive weights, subject to the mass and gap equations, modulo permutations. This is a homeomorphism since locally the simple eigenvalues can be ordered continuously and the weights are the traces of $P$ times their spectral projections. The inverse uses a diagonal unitary and the vector of square roots of the weights.

The weights and angles give $2k$ real variables. The mass gives one real equation and each gap gives $2$. These equations have independent differentials. A real dependence gives a trigonometric polynomial with frequencies in $\{0\}\cup G\cup(-G)$ vanishing at every point by the weight derivatives, and with derivative zero there by the angle derivatives. Multiplication by $z^F$ gives a polynomial of degree at most $2F$ with at least $2k$ zeros counted with multiplicity. It must vanish identically. The permutation action is free and the space is nonempty by the regular polygon. Thus its dimension gives $\#G$ for all large $k$. Equality of the gap counts of $S$ and its Arf closure characterizes the Arf case.
\end{proof}

When $T$ fails to be additive there is another way to go from rank one to higher rank. We give $3$ tests using the return matrix $f$ of Theorem~\ref{seven:rank}. These tests can exclude a size without solving any matrix equations.

\begin{samepage}
\begin{prop}\label{seven:tests} Suppose $qm+t\in E_q(S)$ with $t>0$ and $m+t\notin E_1(S)$. Put $L=T\cap[0,t-1]$. Then
$$L\ne\{0\},\qquad \gcd(L)\mid t,\qquad 2\min(L-\{0\})\le t$$
Moreover, whenever $a\ge0$ and $a+1,\ldots,a+t-1$ lie outside $T$, we have $t\le qa$.
\end{prop}
\end{samepage}

\begin{proof} The jet of $\det f$ through degree $t$ is supported on sums of elements of $L$, since $t\notin T$. It cannot be constant, by Schur uniqueness applied to $z\det f$. Rotation by roots of unity then proves divisibility as in Proposition~\ref{prop:arfcompress}.

Put $j={\rm rank}\,c={\rm rank}\,b$ by unitarity. A $D$-invariant subspace in $\ker b$ is zero, since there $D$ is isometric and has no eigenvalue of modulus one. Dually the $D^icE$ span the state space of dimension $t$. If $j=1$, diagonalize $A$ by constant unitaries on the left and right. Its $q-1$ unit singular values split off constant factors of $f$, leaving a scalar Blaschke product $g$ of degree $t$ supported in $T$. Then $z^mg$ realizes $m+t$, contrary to the hypothesis. Thus $j\ge2$.

Put $d=\min(L-\{0\})$. The first $d-1$ zero coefficients give $bD^ic=0$ for $0\le i<d-1$. Hence
$$cE,\ DcE,\ \ldots,\ D^{d-1}cE$$
are orthogonal spaces of dimension $j$. Indeed $D$ is isometric on $\ker b$ and $c^*D=-A^*b$, so all cross terms vanish. This gives $t\ge dj$. Finally a run as stated puts $D^acE,\ldots,D^{a+t-2}cE$ in $\ker b$, of dimension at most $t-2$. Their successive spans must stabilize there by dimension, giving a $D$-invariant subspace, necessarily zero. Thus $D^ac=0$, so $f$ is polynomial of degree at most $a$. Taking its determinant gives $t\le qa$.
\end{proof}

This applies to the whole family of Theorem~\ref{thm:arfblock}, whether or not its transform is additive.

\begin{samepage}
\begin{cor}\label{seven:ap} For $S=\{0\}\cup\{m+jd:0\le j\le h\}\cup[m+r,\infty)$ with $hd<r\le m$ we have
$$E_q(S)=qE_1(S)=qm+\big(\{nd:0\le nd<r,\ n\le qh\text{ or }nd+hd\ge r\}\cup[r,\infty)\big)$$
for every $q\ge1$.
\end{cor}
\end{samepage}

\begin{proof} For a size $qm+t$ with $m+t\notin E_1(S)$ we have $t<r$, hence $d\mid t$ by Proposition~\ref{seven:tests}. Then $t+hd<r$ by Theorem~\ref{thm:arfblock}, giving a run after $hd$ and $t\le qhd$. Conversely one can distribute $n\le qh$ steps among $q$ summands with at most $h$ steps each. All other listed excesses use just one summand above $m$.
\end{proof}

For example, with $m=r=12$ and $d=h=2$ the missing excess $6$ at rank one occurs at rank $2$, since $30=14+16$. We do not know whether $E_q(S)=qE_1(S)$ always holds.

\section{Paths on the line and on ideals}\label{sec:completepaths}

Which relations between words already follow from the sphere sums and the matching rule? On a line the prescribed crossings can be hard to carry out one at a time. We enlarge the set of paths so that a crossing of incomparable heights can be performed around a square. The main issue is whether this adds relations among the original paths. Throughout this section composition of paths is written from left to right. Reversal with all arrows adjointed is denoted by $*$.

We now allow any additive submonoid $S\subset\mathbb N_0$ satisfying the Arf rule, including $\{0\}$. We use the same matching prescription with $G=\mathbb N_0- S$. The argument of Lemma~\ref{path} uses only finite intervals and still applies. For example $S=d\mathbb N_0$, with $d>1$, imposes commutation between heights in different residue classes.

Take a finite interval of heights, ordered from left to right. Regard heights as edges, with vertices the cuts between them, including the $2$ outside cuts. Give these edges the partial order
$$i\prec j\quad\Longleftrightarrow\quad j-i\in S^+$$
Transitivity is additivity. $2$ different heights commute in the matching rule precisely when incomparable. The following property is the point of the Arf hypothesis. On every subinterval $[h,k]$ with incomparable endpoints, the undirected comparability graph separates $h$ from $k$, by Lemma~\ref{path}. The same argument works for any linearly extended finite poset with this separation property.

In the line category the objects are cuts. Between consecutive cuts there are $N$ forward arrows and their reverses. Use complex linear combinations of paths, impose the original matching relations on paths with the same endpoints and impose at each edge the $2$ relations
$$\sum_i e_i e_i^*=1,\qquad \sum_i e_i^*e_i=1$$
at the appropriate cuts. A cut is also an order ideal, consisting of the heights to its left. The larger category has as objects all order ideals. A step adds an available height or deletes a maximal one. On this graph impose the $2$ displayed relations on each edge, the permutations of same-direction labels in alternating strings on one edge, and commuting squares for $2$ distinct incomparable flips in all orientations. Each square identifies the $2$ routes carrying the same labels on the same heights.

Every line matching holds in the larger category. Indeed, temporarily distinguish occurrences, first keeping the order of visits at each height. Distinct incomparable flips can be interchanged consecutively whenever both orders are needed, because neither changes the other's prerequisites. One can move the next desired letter to the front past the letters preceding it. A letter of comparable distinct height cannot be in the way, by the matching hypothesis. At a fixed height the directions alternate. Labels can be permuted within each run between successive comparable distinct letters by bringing the visits together across incomparable letters. This also handles matchings that change the order among visits to the same height. Indeed, for each comparable distinct occurrence the set of visits to the chosen height preceding it is preserved by the matching. We may therefore first restore their order of occurrence, then permute the labels of each sign within the resulting runs.

To compare the categories during the enlargement we use an elementary matrix observation. Along any fixed path with all possible labels $u_i$ and its starting object $o$, we have $\sum_i u_i u_i^*=1_o$, by successive cancellation. Thus any object connected to a base object $b$ admits a finite family $u_i:o\to b$ with this property. For a second such family $v_j:o'\to b$ we represent an arrow $a:o\to o'$ by the matrix
$$M(a)=(u_i^*a v_j)_{ij},\qquad a=\sum_{i,j}u_i M(a)_{ij}v_j^*$$
where the recovery formula uses $\sum_i u_iu_i^*=1_o$ and $\sum_jv_jv_j^*=1_{o'}$. The image of $M$ is the rectangular corner between the idempotents $(u_i^*u_j)$ and $(v_i^*v_j)$. This argument is purely algebraic. In particular it suffices to test equality of arrows by testing all these base loops.

To pass from cuts to general ideals, we need to interchange excursions past the intermediate edges. We do this by coloring the heights with $2$ colors.

Let the exterior edges of an interval be $h,k$, with $h$ colored red and $k$ blue. Color every comparability component in the interval red or blue, with these prescribed choices. Every red height commutes with every blue height. Let $X$ be a labeled excursion across $h$ and back from the cut just after $h$, and let $Y$ be one across $k$ and back from the cut just before $k$. The ascending interior path $W$ between the $2$ cuts has a red label list $a$ and a blue list $b$. Denote it by $W_{a,b}$. A list on an empty set has one choice.

\begin{samepage}
\begin{lem}\label{lem:twocolor} In the line category,
$$XW_{a,b}Y=\sum_{c,d}W_{c,b}Y W_{c,d}^* X W_{a,d}$$
Here $c$ ranges over red lists and $d$ over blue lists.
\end{lem}
\end{samepage}

\begin{proof} Write the interior walk as red and blue runs $A_1B_1\ldots A_sB_s$, permitting an empty first red or last blue run. If the interior is empty the identity is the matching rule. For a prefix $P$ starting at $o$ and a suffix $T$ ending at $o'$ the insertions at the left and right are
$$1_o=\sum_P PP^*,\qquad 1_{o'}=\sum_T T^*T$$
where the sums range over the labelings. In both sums the $2$ occurrences of each edge have one common dummy label.

On the left-hand side concatenate, from left to right before the original word, the prefix excursions ending just after $A_i$ for $i=1,\ldots,s$ in increasing order. Append the suffix excursions starting just before $B_i$ for $i=1,\ldots,s$, again in increasing order. On the right-hand side insert the prefixes ending after $B_i$ for $1\le i<s$ and append the suffixes beginning before $A_i$ for $2\le i\le s$ in increasing order.

Project onto red letters. The first $s-1$ prefix excursions agree, and the final red prefix on the left is exactly the red part of $W_{c,b}Y W_{c,d}^*$ on the right. The red suffixes agree with one empty excursion omitted. The red part of $W_{a,b}$ matches that of $W_{a,d}$. On blue letters the first prefix on the left is empty and the others agree in order. The first blue suffix on the left is the blue part of $W_{c,d}^*XW_{a,d}$, and the remaining suffixes agree. The blue part of $W_{a,b}$ matches that of $W_{c,b}$. This pairs the dummy indices bijectively, separately for each color. The projected words agree, so matching in their projected orders uses only crossings between colors. Summing gives the identity.
\end{proof}

The ordered visits in the $2$-color construction are checked in \texttt{paths.py} via \texttt{check.py}.

\section{Adding the missing ideals}

\begin{samepage}
\begin{lem}\label{lem:latticeembed} Let $F$ send each cut to its order ideal and each labeled step to the corresponding flip. For every pair of cuts $o,o'$ the map
$$F:\mathrm{Hom}_{\rm line}(o,o')\to\mathrm{Hom}_{\rm ideals}(F(o),F(o'))$$
is injective. Thus equality of paths between cuts can be tested after adjoining all the ideals.
\end{lem}
\end{samepage}

\begin{proof} An inversion of an ideal is a missing height $h$ below a present height $k$ in the linear order. Start with the cuts. Add ideals in order of increasing largest inversion width $k-h$. At positive width the extremal inversion is unique, given by the first missing and the last present height. For a fixed such pair add its entire set of ideals at once, imposing the edge and square relations as they become available. A step from any new ideal that changes an exterior height would create a wider inversion. Thus each new edge, and each newly completed square, is entirely in the interval with exterior heights fixed. For squares, a flip of any exterior coordinate must already occur on one of the $2$ edges at the new vertex. Different pairs of equal width therefore do not interfere.

Within this interval the ideals form a product of the ideals of the red and blue posets, denoted by $\mathcal R,\mathcal B$. We use the same symbols for their path categories with edge and square relations. A product of such categories has tensor products of arrow spaces, since all steps of the $2$ colors can be sorted by squares. The inverse sends a path to the tensor of its $2$ projected paths and extends linearly. A summed edge relation then holds in its own factor while the other factor is unchanged. Before this stage we have the $2$ strips
$$(\mathcal R_+\times\mathcal B)\ \cup\ (\mathcal R\times\mathcal B_-)$$
where $+$ means that $h$ is present and $-$ that $k$ is absent. All vertices in these strips have smaller inversion width. The strips each carry the product relations, and agree on their intersection. We need to ensure that their actions already commute where the missing part would require it.

Take as base $b_0$ the red ideal $\{h\}$ and the blue ideal consisting of all blue heights except $k$. Work in the endomorphism algebra at $b_0$ of the category constructed so far. The red and blue loop algebras there are the images of the full red and blue categories along the respective strips. Write $A_R,A_B$ for these images and $A_R^+,A_B^-$ for the images of loops staying in $\mathcal R_+,\mathcal B_-$ respectively. The strip relations give
$$[A_R^+,A_B]=[A_R,A_B^-]=0$$
and we need $[A_R,A_B]=0$. The full red loop algebra $A_R$ is generated by $A_R^+$ and the elementary $h$ excursions at $b_0$. Indeed during a portion with $h$ absent, each red step has height incomparable with $h$, as $h$ is minimal and its successors require it. Move the initial deletion of $h$ through that portion by squares. The resulting deletion and addition form an excursion that slides back through the portion, with labels unchanged, to its start. At any such start, all red heights other than $h$ present there are incomparable with $h$. Use the paths adding them from $\{h\}$ and their reverses as a family resolving the identity, and slide the excursion along these paths to the base. Explicitly, if $X'$ is this excursion and $X_0$ its version at the base, we have
$$UX'=X_0U,\qquad X'=\sum_U U^*X_0U$$
where the sum runs over the labelings of an ascending path to the site. Within a surrounding loop the $2$ factors around $X_0$ are therefore restricted loops. The dual argument applies to blue excursions across $k$ since $k$ is maximal.

It remains to commute these $2$ elementary excursions $X_0,Y_0$ at $b_0$. Let $B_b$ go from the cut just after $h$ to $b_0$ by adding the interior blue heights, and $A_a$ from $b_0$ to the cut just before $k$ by adding the interior red ones. Within the existing strips $W_{a,b}=B_b A_a$, since $h$ stays present and $k$ absent. The same squares give $X B_b=B_b X_0$ and $A_a Y=Y_0 A_a$. By Lemma~\ref{lem:twocolor} we get
$$B_b X_0Y_0 A_a =\sum_{c,d} B_b Y_0 A_c A_c^* B_d^* B_d X_0 A_a = B_b Y_0 X_0 A_a$$
Multiply by $B_b^*$ on the left and $A_a^*$ on the right and sum. This proves the required commutation.

For precision, this suffices to preserve every old arrow, even when there are paths outside the interval. Let $b_0=(b_R,b_B)$ and let $\rho_R,\rho_B$ be the $2$ loop maps into the old base algebra $A_0$. Their commutation gives a homomorphism
$$\mathrm{End}_{\mathcal R}(b_R)\otimes\mathrm{End}_{\mathcal B}(b_B)\to A_0,\qquad x\otimes y\to \rho_R(x)\rho_B(y)$$
on the tensor product of the $2$ base loop algebras. For each object of the rectangle take families to the base separately in each color, keeping $h$ present and $k$ absent whenever applicable. Their products give matrix idempotents over this tensor product. Map the rectangular matrices of all arrows by the loop homomorphism entrywise. On an old object the resulting idempotent is the matrix of its existing family, since both paths to the base lie in its strip. On old edges in either strip the entries agree by the product rule in that strip. Identify old idempotents with their original objects via the displayed recovery formula, and retain the new ones as formal direct summands of finite sums of the base. Outside the rectangle use the identity on old objects and arrows. This defines a representation of the enlarged category in the additive idempotent completion of the old one, acting identically on the old category. The completion preserves old arrow spaces. Since the original line matchings are kept throughout, induction proves the assertion.
\end{proof}

\section{Polynomial faithfulness and finite models}

Write $\mathcal P(X_S)$ for the subalgebra generated by the coordinates and their adjoints in $C(X_S)$. By Lemma~\ref{lem:latticeembed} we may test the original words on paths between ideals. The isomorphism below for $N\ge2$ also follows from \cite[Theorem 11.2]{vanishing}. The path argument gives a size bound uniform in $S$.

\begin{samepage}
\begin{thm}\label{thm:abstractpath} Let $S\subset\mathbb N_0$ be an additive submonoid satisfying the Arf rule and $N\ge1$. Write $\mathcal A_S$ for the abstract complex $*$-algebra on the sphere and matching relations. The canonical map
$$\mathcal A_S\to\mathcal P(X_S),\qquad x_i\to x_i,\quad y_i\to x_i^*$$
is an isomorphism. Let $F_l$ be the span of words of length at most $l$. For each $l\ge1$ there is a single $*$-representation
$$\pi:\mathcal A_S\to M_d(\mathbb C),\qquad \ker\pi\cap F_l=\{0\},\qquad d\le D(N,l)$$
with a bound uniform in $S$.
\end{thm}
\end{samepage}

\begin{proof} At each height take the commutative polynomial algebra of the complex unit sphere with its ordinary involution, graded by degree $1$ on a coordinate and $-1$ on its adjoint. The sole algebraic relation besides commutativity is $\sum z_i\bar z_i=1$. In real coordinates divide by the monic quadratic in the last variable. The affine remainder vanishes at both square roots over the open unit ball, so its $2$ coefficient polynomials vanish. This also works when $N=1$.

Use the graph product of these algebras with commutation at incomparable heights. Map every path to its product of coordinates, keeping its endpoints fixed. We explain why this is injective on each arrow space of the ideal category. Choose homogeneous vector space bases of the mean-zero polynomials for invariant sphere measure and adjoin $1$. In a product, bring $2$ visits to the same height together whenever all intervening heights commute with it. The intervening flips can be passed by squares, since the $2$ heights are incomparable. The visits at a single height form an alternating string. Its local space is the homogeneous part of degree $0,1$ or $-1$ appropriate to its endpoints. Indeed multiplication orders within each sign can be permuted, and one may pad by $\sum z_i\bar z_i$ to a common length. Every homogeneous polynomial multiple of $\sum z_i\bar z_i-1$ is thus zero as a local relation. Expand in the chosen basis and drop scalar factors, which occur only for returns. Each merger decreases the number of blocks. In a reduced string, successive visits to any one height are separated by a height that does not commute with it.

Reduced tensors are linearly independent up to interchanging adjacent incomparable factors. To recall the graph product construction of Caspers and Fima \cite{cf}, take the vacuum and the orthogonal sum over reduced height strings modulo these interchanges of tensor products of the mean-zero $L^2$ spaces, identifying tensors by the corresponding flips. For a height $i$, separate off a possible initial $i$ factor, movable to the front by interchanges. It is unique if present. This identifies the space with $L^2$ of the $i$th sphere tensored with the sum for strings having no such initial factor, the constant representing its absence. Multiplication on that first space is bounded. For $2$ incomparable heights the $2$ factors can be separated simultaneously, so their operators commute. For a reduced string of heights $i_1,\ldots,i_s$, the corresponding centered factors act on the vacuum $\Omega$ by
$$a_{i_1}\ldots a_{i_s}\Omega=a_{i_1}\otimes\ldots\otimes a_{i_s}$$
in the summand indexed by this string up to flips. The measures have full support, so the polynomial basis vectors remain linearly independent. Moreover any interchange of reduced blocks lifts to squares on the ideals, including blocks of degree zero. The initial ideal and the sequence of degrees determine the orientations. This proves the claimed injectivity.

Separate a polynomial by final displacement and take the finite interval containing all its walks. The line category maps back to the original algebra by forgetting the initial cut, so a nonzero component stays nonzero in that line category. By Lemma~\ref{lem:latticeembed} its graph product coefficient survives in the bounded representation above. Extend to the other heights by scalar sphere points. On the bilateral sum use diagonal coefficients at these heights and the shift of Section 1, with the initial cut at zero. The block row at zero reads exactly these products, and different displacements have different columns. This proves the first assertion.

\emph{A common finite witness.} We adapt the finite separation argument of \cite{original101}. Take all words of length at most $l$ at once and the $2l$ heights from $-l$ to $l-1$. At each height choose finitely many complex unit vectors on which evaluation is injective on the coordinate polynomials of degree at most $l$. For the local polynomials $V_l$ of degree at most $l$ we can choose an injective map
$$V_l\to\mathbb C^a,\qquad f\to(f(\xi_1),\ldots,f(\xi_a)),\qquad a\le\binom{2N+l}{l}$$
since adjoining a point where a surviving polynomial is nonzero decreases the dimension of the kernel. Choose local bases containing $1$ and adapted to the degree filtration. All blocks arising by reduction of our words lie in these finite spaces, since merging adds at most the $2$ degrees. Their evaluation images extend to bases containing $1$ of the finite function algebras. The reduced tensors therefore stay independent under specialization. Here one may use any linear complement of the constants in the reduced tensor argument, by splitting off the initial slot algebraically and acting by left multiplication.

By finite Fourier inversion the functions on $a$ points form the group $*$-algebra of a cyclic group of order $a$. The graph product of the finite function algebras is the group algebra of the graph product of these cyclic groups, by the presentations. By Berlai and Ferov \cite{bf}, this group is residually finite. Take a finite quotient injective on the union of the group supports of the evaluated words, using a product of separating quotients for the finitely many pairs. Its regular representation gives finite matrix coefficients preserving all linear dependencies and independencies of the graph images.

To make the shift finite we need only protect the positive differences of heights at which commutation is \emph{not} imposed. Write $D=S\cap[1,2l-1]$ and choose the even period
$$
P=\begin{cases}
  4l+2,&D=\emptyset,\\
2\big((l+1)\min D+\sum_{a\in D}a\big),&D\ne\emptyset \end{cases}
$$
Then $P>2l$. If $a\in D$, both $P$ and $P-a$ belong to $S$, so every positive distance congruent to $\pm a$ modulo $P$ belongs to $S$. Repeat the interval matrices with this period and fill unused heights by a fixed scalar sphere point. Distinct copies of one height commute because its local family is commutative. Thus every pair at a gap commutes, including across periods. The cyclic shift now gives a $*$-point, and the columns at row zero still distinguish every displacement from $-l$ to $l$.

Only finitely many patterns $D$ occur. The local evaluations can be fixed for $N,l$, and each pattern needs just one finite quotient and one period. Taking the largest resulting dimension proves uniformity.
\end{proof}

The program \texttt{periods.py} checks the periods in this construction. The interval of length $2l$ protects all walks at once. How much of $S$ can we actually read from identities of length $l$?

\begin{samepage}
\begin{thm}\label{short:gap} For $N\ge2$ let $I_l(S)$ consist of all linear identities among words of length at most $l$, including adjoints. For Arf monoids $S,S'$ we have
$$I_l(S)=I_l(S')\quad\Longleftrightarrow\quad S\cap[1,l/2-1]=S'\cap[1,l/2-1]$$
for every $l\ge1$. If $d$ is the first positive integer at which the monoids differ, the dimensions of $F_l$ first differ at $l=2d+2$. The larger dimension belongs to the monoid containing $d$.
\end{thm}
\end{samepage}

\begin{proof} Compare walks from $0$ to the same cut $p$. Consider heights $h<k$ and put $D=k+1-h$. A walk visiting $h$ before $k$ passes through the vertices $h,k+1$ in this order. A walk visiting $k$ before $h$ passes through them in reverse order. Their respective lengths are at least
$$|h|+D+|k+1-p|,\qquad |k+1|+D+|h-p|$$
whose sum is at least $4D$. Thus if $l<2D$, all visits to these heights have the same relative order in all the walks under consideration. In particular no walk contains $h,k,h$ or $k,h,k$ in that order.

Use the same local bases in the graph products of Theorem~\ref{thm:abstractpath}. Merge equal heights across commuting factors, keeping the product at the first position and deleting both positions for a scalar term. Every remaining height list is a subsequence of the original walk. Hence no merger tests a distance $k-h>l/2-1$. To compare reduced tensors, match occurrences in order at each height and compare the basis labels. Equality up to swaps requires exactly that each pair of distinct noncommuting heights retain its relative order. Indeed one can move the desired first factor to the front, then repeat. For the larger distances the order is automatic by the length bound. Thus agreement on the indicated interval gives identical expansions up to a common identification of the basis tensors, and the same linear identities.

Conversely, we can test the single distance $d$ by a polynomial of length $2d+2$. Put
$$X=x_1^*x_1,\qquad Y=x_1x_1^*,\qquad W_a=x_{a_1}\ldots x_{a_{d-1}},\qquad C_d=\left[X,\sum_a W_a Y W_a^*\right]$$
summing over the $N^{d-1}$ labelings, with $W_a=1$ for $d=1$. The heights of $X$ and of the central excursion $Y$ are $-1$ and $d-1$. If $d$ is a gap, color their comparability components red and blue respectively as in Section 7. Sort the blue factors of $W_a$ before the red ones. The latter commute with $Y$ and disappear on summing their labels by the sphere equations. What remains is blue and commutes with $X$.

If $d\in S$, specialize the intermediate spheres at $(1,0,\ldots,0)$. The coefficient of $C_d$ becomes the commutator of $|z_1|^2$ in $2$ free copies of the sphere algebra. Subtract the mean from each factor. Both are still nonzero since $N\ge2$, and the $2$ orders give distinct reduced tensors. Thus $C_d=0$ exactly at the gaps.

Finally at the first difference $d$ we may fill both tails above $d$ by all integers. The Arf rule is preserved, and the identities at $2d+2$ are unchanged by the first part. The monoids are now nested. Declaring $d$ a gap imposes more commutations, and $C_d$ makes the quotient strict in that degree.
\end{proof}

Thus even the sequence $\dim F_l$ recovers $S$. For $N=1$ the coordinate is just a unitary and all monoids give the same identities. For $N=2$ the program \texttt{short.py} compares the kernels on the $5461$ words through length $6$ for the $11$ profiles on $[1,5]$. The numbers of distinct kernels for $l=1,\ldots,6$ are
$$1,\ 1,\ 1,\ 2,\ 2,\ 3$$
as predicted. Reduction modulo $2^{31}-1$ gives ranks $2184,2256,2703$ at length $6$, for the prefixes $\emptyset,\{2\},\{1,2\}$ respectively.

\section{Common parameters for a resolution}\label{sec:fixedjets}

Let $R$ be a complete reduced complex curve ring with maximal ideal $J$ and normalization a product of formal power series rings. We use the simultaneous realization convention of \cite{original101}. A blowup divides the maximal ideal by an element having minimal positive order on every branch and adjoins the quotients. Its local factors give the children of the node. The monomial model $A_T$ of the multiplicity tree is obtained recursively from the product of child models by multiplying by the family of minimal monomials and adding the common constants. At a smooth separate leaf use its full normalization ring. For the Arf closure the corresponding recursion uses an actual minimal element, by the blowup formula for Arf rings of Lipman \cite{lip}, as used in \cite{original101}. At a node $v$ of the tree let $R_v$ be the actual local ring of the transform, $J_v$ its maximal ideal and $I(v)$ its set of branches. Put $m_{vi}=m_{ih}$ for a node at depth $h$ on branch $i$. For a single choice of normalization parameters $s_i$, the simultaneous division at $v$ requires
$$Z_v=(s_i^{m_{vi}})_{i\in I(v)}\in J_v$$
A common nonzero scalar at a node makes no difference. We stop each path when its branch is separate and smooth. The rings here are subrings of the fixed product of normalization rings. Changing a minimal-order element used to compute a blowup does not change this subring. In fact the ratio of $2$ such elements is a unit in the blowup formed with the denominator, with inverse in that ring by reduction modulo the conductor. Interchanging the $2$ elements gives both inclusions.

The obstruction already occurs for a single branch. In the following family the Arf closure is monomial in $t$, and the first transform imposes an additional coefficient condition.

\begin{samepage}
\begin{thm}\label{thm:arfcounter} For every $n\ge3$ and $m\ge n(n-1)$ the branch
$$R=\mathbb C[[t^m,t^{m+n}+t^{m+n+2},t^{m+n+1}]]$$
has multiplicities $m,n,1,1,\ldots$ and
$$R^{Arf}=\mathbb C+\mathbb C t^m+t^{m+n}\mathbb C[[t]]$$
There is no single parameter realizing both singular stages of its resolution. In particular the condition $R^{Arf}=A_T$ in suitable parameters is insufficient even for a single branch.
\end{thm}
\end{samepage}

\begin{proof} Write $L=\mathbb C[[t]]$ and $A=\mathbb C[[t^n+t^{n+2},t^{n+1}]]$. The normalization is indeed $L$. The orders $m,m+n,m+n+1$ have greatest common divisor $1$, so their additive semigroup contains all sufficiently large integers. Subtracting successive leading terms therefore puts a tail $t^aL$ inside $R$. This gives the full fraction field, and $L$ is finite over $\mathbb C[[t^m]]\subset R$. The values $n,n+1$ generate all integers at least $n(n-1)$, since
$$qn+r=(q-r)n+r(n+1)$$
for $q\ge n-1$, $0\le r<n$. Subtracting successive leading terms shows that $t^{n(n-1)}L\subset A$. In this subtraction the degrees of the products in the $2$ generators tend to infinity, so the resulting sums converge in the complete ring. In particular $t^m\in A$. In the first case $n=3$ the orders $6,7,8$ come from the products of $2$ generators. Multiplication by the first generator then gives all higher orders.

Dividing by $t^m$ at the first blowup of $R$ therefore gives $A$. Indeed the blowup contains the $2$ indicated generators and is complete, being a finite algebra over the complete local ring $R$ inside its normalization. The reverse inclusion follows since the maximal ideal of $R$ is generated by the $3$ displayed series and their quotients by $t^m$ belong to $A$. The next blowup contains the parameter $t/(1+t^2)$ and is smooth. Thus $A^{Arf}=\mathbb C+t^nL$, and the Arf blowup formula with $t^m$ gives the claim.

Normalize a putative parameter to have leading coefficient $1$. Every element of $R$ has zero coefficients at $m+1,\ldots,m+n-1$, since $m\ge n$. Thus
$$s^m\in R\quad\Longrightarrow\quad s=t+O(t^{n+1})\quad\Longrightarrow\quad s^n=t^n+O(t^{2n})$$
On the other hand $[t^n]f=[t^{n+2}]f$ for every $f\in A$. Since $2n>n+2$, the corresponding coefficients of $s^n$ are $1$ and $0$, ruling out membership in $A$.
\end{proof}

The smallest displayed example is $\mathbb C[[t^6,t^9+t^{11},t^{10}]]$. Replacing $t^{m+n}+t^{m+n+2}$ by $t^{m+n}$ gives the same Arf closure and a realization in $t$. Thus even knowledge of the Arf closure as an embedded ring can lose the obstruction.

Fix reference parameters $t_i$ and write $c_{vi}$ for the conductor exponents of $R_v$. The transforms can be computed before searching for new parameters, using the blowup algorithms of Arslan and \c{S}ahin \cite{as} for one branch and Maugeri and Zito \cite{mz} for several branches. Here we ask for one change of coordinates compatible with all those transforms. Only the finite part of the tree through the last nonsmooth or unseparated node is needed. Define
$$d_i=\max\big(\{1\}\cup \{c_{vi}-m_{vi}:i\in I(v)\}\big),\qquad s_i=\sum_{j=1}^{d_i}a_{ij}t_i^j$$
For each node let $\mathcal L_v$ be a basis of linear forms annihilating the image of $R_v$ in $\prod_{i\in I(v)}\mathbb C[t_i]/(t_i^{c_{vi}})$. In these formulas a factor of length zero is the zero vector space.

\begin{samepage}
\begin{thm}\label{thm:fixedjet} With an auxiliary unknown $u$, form the polynomial ideal
$$\mathfrak a=\left( u\prod_i a_{i1}-1,\quad \ell\big((s_i^{m_{vi}}\bmod t_i^{c_{vi}})_{i\in I(v)}\big) \ :\ v\text{ a node},\ \ell\in\mathcal L_v \right)$$
over $\mathbb C$ in $u$ and the $a_{ij}$. The criterion for common parameters is
$$\exists\,(s_i)\ \text{parameters with } Z_v\in J_v\ \text{for all }v\quad\Longleftrightarrow\quad 1\notin\mathfrak a$$
Every solution works with arbitrary higher parameter coefficients. In particular polynomial parameters of the displayed degrees suffice.
\end{thm}
\end{samepage}

\begin{proof} Membership in $R_v$ is detected modulo its conductor. For $m=m_{vi}\le l<c_{vi}$ the coefficient is
$$[t_i^l]s_i^m=\sum_{\substack{j_1+\ldots+j_m=l\\j_1,\ldots,j_m\ge1}}a_{ij_1}\ldots a_{ij_m}$$
so each index satisfies $j_k\le l-m+1\le c_{vi}-m_{vi}$. The first generator enforces invertibility of each change of parameter, and all other equations are exactly the required membership conditions. The weak Nullstellensatz proves the assertion. In particular a Gr\"obner basis test over an effective coefficient field decides the question after base change to $\mathbb C$.
\end{proof}

Even a single common choice of parameters allows the input moments to vary. We next describe what such a choice guarantees for the same initial models, and give a separate test if one requires generation of every actual transform by the resulting models.

\begin{samepage}
\begin{prop}\label{prop:schurpropagate} Assume the test of Theorem~\ref{thm:fixedjet} succeeds and use the resulting parameters. Choose $B=(B_i)\in J$ consisting of finite Blaschke products, each of degree strictly greater than the sum of the multiplicities on its path before reaching a separate smooth node. At a node $v$ with input $B_v$ divide by $Z_v$. On each child $w$ put
$$D_w=(B_v/Z_v)|_{I(w)},\qquad a_w=D_w(0),\qquad B_w=\frac{D_w-a_w}{1-\overline{a_w}D_w}$$
Here $D_w(0)$ is one scalar common to the branches of $w$. The recursion is well defined on the same initial family through all splittings, with $B_w\in J_w$ and exactly $m_{vi}$ degrees removed on each branch at that step.
\end{prop}
\end{samepage}

\begin{proof} The assertion follows by induction. Division of an element of $J_v$ by $Z_v$ puts it in the blowup, whose factors are the child rings. Each has residue field $\mathbb C$ with common constant term on its branches. The degree hypothesis leaves positive degree after division, so $|a_w|<1$. The denominator has nonzero constant term $1-|a_w|^2$ and is a unit in the child ring. The disk automorphism preserves degree and the numerator vanishes at the origin. Thus
$$B_w\in J_w,\qquad \deg B_{wi}=\deg B_{vi}-m_{vi}\qquad(i\in I(w))$$
where the second index indicates the branch. Initial models of the required large sizes exist, for example by putting the individual monomials in the conductor.
\end{proof}

\section{Simultaneous generation of transforms}

For a stronger requirement, ask whether at each node the descended series $B_v$, as the initial models range over a single finite family, generate $R_v$ as a complete local algebra. Equivalently we may use $M_v-1=B_v/(1-B_v)$ throughout. The following rank test keeps the normalization parameters fixed and uses no bound on the moduli of the initial parameters other than the open disk condition.

Include the first separate smooth node on each path in the test. Write $b_{vi}$ for the sum of the multiplicities on branch $i$ strictly before $v$. Put
$$l_{vi}=\max(1,c_{vi}),\qquad K_i=\max_{v:\,i\in I(v)}(b_{vi}+2l_{vi}),\qquad e_v=\dim_{\mathbb C} J_v/J_v^2,\qquad e_*=\max_v e_v$$
Use coefficients in the successful parameters $s_i$. Let $W_0$ be the image of $J$ modulo the branch ideals $(s_i^{K_i})$ and choose linear coordinates $p$ on this complex vector space. Starting from the variable jet $p$, perform the divisions and disk transformations of Proposition~\ref{prop:schurpropagate} through order $K_i-b_{vi}-1$ at node $v$. Project its output to $J_v/J_v^2$, calling the result $F_v(p,\bar p)$. In a fixed basis these are rational functions of the real and imaginary parts of $p$, regular near zero. Clear the denominators by one scalar polynomial nonzero at zero. Let $C_v$ be the complex matrix whose columns are the coefficient vectors of the resulting polynomial, one for each real monomial.

\begin{samepage}
\begin{thm}\label{thm:schurrank} In the given parameters, generation by one common family whose recursions reach every terminal node with positive degree is possible if and only if
$$\operatorname{rank}_{\mathbb C} C_v=e_v \quad\text{for every }v$$
When possible, exactly $e_*$ initial families of branch functions suffice and are necessary, and each family may use degree $K_i$ on branch $i$.
\end{thm}
\end{samepage}

\begin{proof} The ideal $J_v$ contains the product of the branch ideals of orders $l_{vi}$, so its square contains the product of those of orders $2l_{vi}$. These cutoffs suffice for the projection. Each division loses exactly the indicated number of jet positions, and the disk automorphisms use only the remaining jets. All denominators can be taken to be products of the successive nonvanishing denominators after clearing earlier ones, so the formulas apply to every admissible input of the indicated positive remaining degrees.

For any sufficiently small open ball $B$ about zero we have
$$\operatorname{im} C_v=\operatorname{span}_{\mathbb C}\{F_v(p,\bar p):p\in B\}$$
in $J_v/J_v^2$. Indeed a linear functional annihilates these values exactly when the corresponding polynomial vanishes on an open ball, hence identically. This also shows that all admissible values, including those outside the ball, belong to that span. Necessity follows by passing to the cotangent space. Conversely if all ranks are full, at each node some maximal minor of the $e_*$ variable outputs is nonzero as a rational function on the product of small balls. The simultaneous nonvanishing of these finitely many selected minors holds on a dense open subset, by taking the product of their numerators.

Choose such $e_*$ small jets. Each lifts on branch $i$ to a product of degree $K_i$ by Proposition~\ref{schur}. These lifts still belong to $J$ by the conductor bound at the root. The propagated classes span every $J_v/J_v^2$, hence generate the corresponding complete local rings by successive approximation as in \cite{original101}. At a node attaining $e_*$ fewer inputs cannot span. This proves optimality.
\end{proof}

The stronger test can also be made before choosing the parameters. For this purpose replace $d_i$ in Theorem~\ref{thm:fixedjet} by $\max(d_i,K_i)$. Express the jets of the input and the outputs in the reference coordinates using the truncated inverse changes of variable, whose coefficients are rational in the $a_{ij}$ with denominators powers of $a_{i1}$. Equivalently, use $e_*$ variable initial jets and write $M_v$ for the matrix of their projected outputs. The full rank condition at $v$ is
$$\sum_{\#H=e_v}|\det M_v(H)|^2>0$$
where $H$ selects $e_v$ columns of $M_v$. The jets here can be formal, because any nonzero minor for fixed parameters is nonzero on a dense subset of arbitrarily small jets. This gives a finite real polynomial test, by separating real and imaginary parts and clearing nonzero denominators. One may use the signed trace procedure above on the sum of squares of the real equations, encoding each condition $f\ne0$ by $u_f|f|^2=1$ with a fresh real variable. The count then uses ordered real coefficients from the data. Thus the coordinate question and the additional generation requirement have separate finite criteria.

For a single branch the parameter question of Theorem~\ref{thm:fixedjet} has a simpler answer. It suffices to test one explicit parameter, computed from any element of minimal order.

\begin{samepage}
\begin{thm}\label{seven:onebranch} Let $R$ be a branch with successive transforms $R=R_0\subset R_1\subset\ldots$ of multiplicities $m_0,m_1,\ldots$, inside $L=\mathbb C[[t]]$. Let $x\in R$ have order $m_0$ and let $y\in L$ be a parameter with $y^{m_0}=x$. Then a parameter $s$ of $L$ with
$$s^{m_h}\in R_h\qquad(h\ge0)$$
exists if and only if $y$ has this property. In that case the parameters with this property are the products $yw$ with $w$ a unit of $R_1$ and $xw^{m_0}\in R$.
\end{thm}
\end{samepage}

\begin{proof} Let $s$ be such a parameter. Then $s^{m_0}$ and $x$ are elements of $R$ of the minimal order $m_0$, so the ratio $u=x/s^{m_0}$ is a unit of $R_1$, as explained at the beginning of Section 10. Write $u=c(1+n)$ with $c\in\mathbb C$ nonzero and $n$ in the maximal ideal of $R_1$. The binomial series
$$(1+n)^{1/m_0}=\sum_{i\ge0}\binom{1/m_0}{i}n^i$$
converges in the complete ring $R_1$, and its $m_0$-th power is $1+n$. Since $(y/s)^{m_0}=u$, the series $y/s$ and $c^{1/m_0}(1+n)^{1/m_0}$ differ by a root of unity. Thus $w=y/s$ is a unit of $R_1$, hence of every $R_h$ with $h\ge1$, and
$$y^{m_h}=s^{m_h}w^{m_h}\in R_h\qquad(h\ge1)$$
while $y^{m_0}=x\in R$. Conversely, multiplying $y$ by any unit of $R_1$ preserves all the conditions for $h\ge1$. The only condition left is the one at the root.
\end{proof}

Thus for one branch the test is a linear membership test for the jets of $y^{m_h}$, modulo the conductors, with $y$ computed to finite order. For Theorem~\ref{thm:arfcounter} we can take $x=t^m$ and $y=t$, and the obstruction is simply $t^n\notin\mathbb C[[t^n+t^{n+2},t^{n+1}]]$.

The obstruction appears already in multiplicity $4$. Take $x=t^4+t^5$ and $R=\mathbb C[[x,xt^2,xt^5]]$. The first transform is $\mathbb C[[t^2,t^5]]$, so the multiplicities are $4,2,2,1$. Here
$$y=t(1+t)^{1/4},\qquad y^2=t^2+\frac{t^3}{2}+O(t^4)$$
The coefficient of $t^3$ vanishes for every element of $\mathbb C[[t^2,t^5]]$. Thus $y^2$ fails the membership test already at the first transform, and there is no common parameter. The program \texttt{parameters.py} implements the test with exact truncated series over a prime field. It confirms these $2$ examples, the absence of obstruction for $\mathbb C[[t^m,t^{m+n},t^{m+n+1}]]$, and its independence from the choice of $x$, for monomial curves in random parameters.

In fact $4$ is the smallest initial multiplicity allowing an obstruction. If $m_0\le3$, use $y^{m_0}=x$ until the multiplicity drops. The only possible drop to a singular stage is from $3$ to $2$. Its ring contains elements of orders $2$ and $3$, hence the whole ideal $t^2L$ by successive subtraction, and its next transform is smooth.

There is also a finite choice of roots for several branches when, at each node $v$, the ratios $m_{vi}/m_i$ have a common value $\lambda_v$ on its branches, with $m_i$ the initial multiplicities. Fix a minimal element $x=(x_i)$ at the root and try all choices $y_i^{m_i}=x_i$. If $s_i$ work, the ratios $u_i=x_i/s_i^{m_i}$ form a unit on each first transform. On each such local factor write $u=c(1+n)$ with $c$ the common constant. Choose a logarithm of $c$ and use the series for $\log(1+n)$. Then
$$y_i=s_i\exp\left(\frac{\log u_i}{m_i}\right),\qquad (y_i^{m_{vi}})_{i\in I(v)}=Z_v\exp(\lambda_v\log u)|_{I(v)}$$
at every descendant, where the multiplier is a unit of $R_v$. Thus one of the tested choices works. Without this proportionality the same multiplier need not belong to the local ring.

\medskip\noindent\emph{Scope and further questions.} For arbitrary gaps the signed test determines membership but can have exponential matrix order. A small combinatorial formula comparable to Theorem~\ref{thm:arfblock} for several disjoint blocks remains desirable. Whether matrices separate the completed sphere algebra remains open. Finally the parameter test uses the actual rings along the tree. The counterexamples show why the multiplicity tree alone cannot decide the question.

\section{Computational checks}

The programs are available on the authors' GitHub pages. From the directory containing the scripts run \texttt{python3 -B check.py} with Python 3.11 or later, NumPy, SymPy and assertions enabled. Compare with \texttt{verified.txt}. The computations of Sections 7 and 9 use \texttt{paths.py} for the $8191$ colorings of $0$ through $12$ interior heights, \texttt{periods.py} for the $391$ profiles through length $8$ and \texttt{short.py} for the kernels through length $6$ at $N=2$. The programs \texttt{necklaces.py} and \texttt{ranks.py} check the quadrature ranks and the $309$ models of Section 6. The program \texttt{parameters.py} tests single branches by truncated series modulo $1000003$.

Here are exact computations for all numerical semigroups with largest gap $F\le12$. Write $k=m+t$, $J=\{j-m:j\in G,\ j>m\}$. To realize $k$ it suffices to find a Blaschke product $f$ of degree $t$ with $f_j=[z^j]f=0$ on $J$, since then $B=z^mf$ works.

\begin{samepage}
\begin{prop}\label{seven:two} The following patterns are impossible, even if further zeros are imposed.
$$\begin{array}{|c|c|}\hline t&\text{Required zeros}\\ \hline
3&2,3,5\\
4&1,3,4,6\\ \hline\end{array}$$
In the second row, vanishing at $1,3$ already forces $f$ to be even.
\end{prop}
\end{samepage}

\begin{proof} At degree $3$ write, up to phase, $f=Q^*/Q$ with
$$Q=1+az+bz^2+cz^3,\qquad Q^*=z^3\overline{Q(1/\bar z)}$$
where $Q$ has no zeros on the closed disk. Neither $f_1$ nor $f_4$ vanishes by the run argument of Proposition~\ref{prop:arfcompress}. Comparing coefficients in $Qf=Q^*$ gives
$$f_0=\bar c,\qquad f_4=-cf_1,\qquad 0=f_5=-af_4$$
so $c\ne0$ and $a=0$. Now $b\bar c=\bar a=0$ in degree $2$, whence $b=0$ and $f_1=0$, a contradiction. At degree $4$ the jets of $f(z)$ and $f(-z)$ agree through degree $4$. Schur uniqueness gives $f(z)=g(z^2)$, with $g$ of degree $2$. Its coefficients at $2,3$ would both vanish, again impossible.
\end{proof}

For the positive cases we give exact Schur parameters. Start at $H_t(z)=1$ and put
$$H_i(z)=\frac{c_i+zH_{i+1}(z)}{1+c_izH_{i+1}(z)}\quad(i=t-1,\ldots,0),\qquad f=H_0$$
with real $|c_i|<1$. Each step increases the degree by one. With $u=\sqrt2$ and $v=2\sqrt{30}/15$ we obtain the following zeros.
$$
\begin{array}{|c|l|l|}\hline
t&\text{Zero indices}&(c_0,\ldots,c_{t-1})\\ \hline
3&3,5&(4u-6,(7+4u)/17,(1+2u)/4)\\
3&2,3,7&(3/8,4/5,2/3)\\
4&1,4,5&(-3/16,0,10/13,39/46)\\
4&2,4,5&(-1/4,-v,-2/7,v)\\
4&1,4,6&(-2/9,0,6/7,7\sqrt3/13)\\
5&1,2,5,6&(-35/36,0,0,9/16,4/5)\\
5&1,2,5,8&(-55/84,0,0,11/25,5/6)\\
6&1,2,4,6,7&(11/45,0,0,-5/6,0,2/3)\\ \hline
\end{array}
$$
To verify a row start with $Q=1$ and replace $Q$ by $Q+c_i zQ^*$ in reverse order, reversing at the current formal degree. Divide the final reversal by $Q$ through the last indicated index. The program \texttt{exact.py} does this in exact arithmetic.

For example $S=\{0,4,7,8\}\cup[11,\infty)$ and $k=9$ give the first row of degree $5$. It reads
$$f=\frac{c+z^3g}{1+cz^3g},\qquad g=\frac{9/16+5z/4+z^2}{1+5z/4+9z^2/16},\qquad c=-35/36$$
where $g_0=9/16$, $g_1=35/64$, $g_2=0$ and $g_3=-315/1024$. Thus $g_3=cg_0^2$, which cancels the coefficient of degree $6$ in $f$. The zeros at $1,2,5$ are immediate.

\begin{samepage}
\begin{thm}\label{seven:table} For the $170$ numerical semigroups with $1\le F\le12$ we have $E_q(S)=qE_1(S)$ for every $q\ge1$. The counts for rank one are
$$
\begin{array}{|l|rrrrrrrrr|r|}\hline
F&1\text{-}4&5&6&7&8&9&10&11&12&\text{Total}\\ \hline
\text{Semigroups}&6&5&4&11&10&21&22&51&40&170\\
\#(\widehat S-S)&0&1&1&5&5&16&19&58&49&154\\
\#(E(S)-S)&0&1&1&4&4&12&15&43&36&116\\
\#(\widehat S-E(S))&0&0&0&1&1&4&4&15&13&38\\ \hline
\end{array}
$$
where each column sums over the indicated semigroups.
\end{thm}
\end{samepage}

\begin{proof} The program \texttt{small.py} decides membership successively below $F$, forcing sums and excluding choices generating $F$. It computes Arf closures by Lemma~\ref{path}. The program \texttt{exact.py} checks the list against all binary choices below $F$. For each candidate in $\widehat S-S$ use the largest element rule of \cite{original101}, common divisors and the run test of Proposition~\ref{prop:arfcompress}, the additive transform, the criterion for $m+2$ and the residue test of Corollary~\ref{cor:sparseresidue}. This leaves $15$ cases, one at $F=10$, $8$ at $F=11$ and $6$ at $F=12$. The Schur table realizes $12$ of them. Proposition~\ref{seven:two} excludes precisely the remaining $3$, all at $k=9$ or $10$.

For higher ranks test $qm+t$ only when $1\le t\le F-m$ and $m+t\notin E_1(S)$. Form the sums of $q$ elements of $E_1(S)-m$ through $t$. If $t$ is missing, apply the $3$ tests of Proposition~\ref{seven:tests} in order. The program \texttt{ranksets.py} excludes $512,10,12$ cases respectively, leaving none. The first test includes $L=\{0\}$. It suffices to take $2\le q\le\max(2,t)$, since the sums through $t$ then stabilize and all exclusions at the last rank use one of the first $2$ tests, independent of $q$.
\end{proof}

Here is the complete list of exclusions, compressed by translation. Put $w=F-m$, $L=T\cap[1,w]$ and $H=(\widehat S-E(S))-m$. The rows with $H\ne\emptyset$ are exactly
$$
\begin{array}{|c|l|l||c|l|l|}\hline
w&L&H&w&L&H\\ \hline
3&1&2&5&1,3&2\\
4&1&2,3&5&1,3,4&2\\
4&1,3&2&5&1,4&2,3\\
5&1&2,3,4&6&2,5&4\\
5&1,2&3&7&1,4,5,6&2\\
&&&7&4,5&6\\ \hline
\end{array}
$$
where entries in the $L,H$ columns are lists of elements. For instance $w=5$, $L=\{1,4\}$ means that between $m$ and the conductor the only further elements of $S$ are $m+1$ and $m+4$. The excluded sizes in the Arf closure are $m+2$ and $m+3$.

In fact the table and the rank formula apply for \emph{arbitrary} $m$ when $F-m\le5$. Indeed $E_q(S)-qm$ depends only on $T$. To change $m$ while keeping $T$, keep the same unitary return block $V$ of Theorem~\ref{seven:rank} and change the number of copies of $E$ before the return. The gap condition is exactly support of $f$ in $T$, and spanning is equivalent to $D$ having no eigenvalue of modulus one. Indeed any orthogonal complement to the translates lies in the last block and there $U$ acts by $D$.

Likewise $\widehat S^+-m$ is the smallest Arf semigroup containing $T$. It is Arf and, conversely, for any such semigroup $A$ the set $\{0\}\cup(m+A)$ is Arf since $m\in T\subset A$. For $1\le w\le5$ take the new multiplicity $w+1$. Every pattern then gives a semigroup, since twice the multiplicity exceeds the new largest gap $2w+1\le11$. This reduces every rank to the census. For $w<1$ the original semigroup already contains the full tail from $m$.

For comparison, \texttt{python3 -B check.py -{}-search} also runs the numerical searches with SciPy, recorded in \texttt{searches.txt}. The program \texttt{second.py} tests the degree $2$ rule and the products for $5\le q\le39$. Using \texttt{sizes.py}, the program \texttt{compare.py} searches the $47$ candidates through $F=10$ and the $14$ additional cases at $F=11,12$. Its answers agree with the exact tests. For rank $2$, \texttt{necessity.py} measures spanning by the least singular value of the matrix of translates. These searches illustrate the results. Only the exact arguments exclude dimensions.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}